\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[hmargin=26mm,vmargin=24mm]{geometry}
\usepackage{xcolor}
\usepackage{tikz}
\definecolor{ink}{HTML}{16476B}
\usepackage[colorlinks,allcolors=ink]{hyperref}

\newcommand{\PaperTitle}{Harmonic Cutoffs and the Rank Cost of Symmetry in Lifting Sign Matrices}
\newcommand{\VersionDate}{26 December 2026}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries Harmonic Cutoffs and the Rank Cost\\of Symmetry in Lifting Sign Matrices}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace \VersionDate%
\enspace$\cdot$\enspace\href{https://doi.org/10.5281/zenodo.25648248}{doi:10.5281/zenodo.25648248}%
\enspace$\cdot$\enspace\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks[1]

\newcommand{\rk}{\operatorname{rank}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\F}{\mathbb F}
\newcommand{\cE}{\mathcal E}
\newcommand{\cB}{\mathcal B}
\newcommand{\cM}{\mathcal M}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ac}{\alpha_*}
\newcommand{\code}[1]{\texttt{#1}}
\newcommand{\Ri}{R_{\mathrm{inv}}}
\newcommand{\Rf}{R_{\mathrm{free}}}
\begin{document}
\maketitle
\vspace{-1em}
\begin{abstract}
How much can the rank of a lift increase if it must preserve
permutation symmetry? For invariant integer matrices on the Boolean
lattice we first characterize when an invariant lift can eliminate all harmonic
blocks of degrees at least \(m\). This is possible exactly when the
modulus divides every consecutive difference of order \(m\) in
intersection size at fixed weights. For sign matrices with extremal
positive difference gcd \(2^m\), we determine several sharp rank
thresholds modulo four. At order two the least uniform rational rank
bound for invariant lifts is \(N(N-1)+2\) for \(N\ge4\).
Dropping symmetry saves \(N/2-1\) at even lengths and nothing at odd
lengths. At \(N=8\) and \(m=4\) the invariant minimum is 242,
while 239 suffices without symmetry. At order three both bounds
equal \(5N^2-13N+2\) for odd \(N\ge15\), and for \(N\ge6\)
both fall below \(\binom N3-\binom N2\) exactly when \(N\ge34\).
For prime \(m+1\) and \(N\ge2m\), each bound falls below the
degree-\(m\) multiplicity \(\binom Nm-\binom N{m-1}\) exactly when
\(m\ge4\) and \(8m(N-m+1)<N^2+3N\).
We formalize the proofs in Lean~4.

\par\smallskip
{\footnotesize\noindent\textit{Keywords.} Integral lifts, sign matrices,
finite differences, Boolean lattice, rank bounds.\par}
\end{abstract}

\section{The cost of retaining symmetry}\label{sec:intro}
Given the residues of an integer matrix, how small can the rank of an
integer representative be? Nilsson~\cite[Lemma~8]{N} treats a fixed
congruence class with real rank as the objective.
Gao~\cite[Section~2.1]{G} describes the minimum lift rank over \(\Q\)
in terms of Smith form. Here the input has a group of symmetries.
We ask for the least rank sufficient for every input in a class,
first allowing arbitrary lifts and then requiring the lift to preserve
the group action. The second requirement can change the answer.

Index rows and columns by subsets of \([N]=\{1,\ldots,N\}\).
A matrix \(Y\) is invariant if
\[
 Y_{\pi X,\pi Z}=Y_{X,Z}\qquad(X,Z\subseteq[N],\ \pi\in S_N).
\]
We take \(Y\) to be an invariant sign matrix.
Modulo two every such matrix has the same residues as the all-ones
matrix \(J\). Modulo four we retain the sign at every entry.
This is the first power of two for which subtracting a row of ones
and dividing by two can reveal binary rank. Lemma~\ref{lem:anchor}
makes this observation precise. For comparison, in the matrix
rigidity problem one counts how many entries must change to lower
rank, as in the study of Walsh signs \((-1)^{|X\cap Z|}\) by Alman
and Williams~\cite[Definition~1.1 and Section~3]{AW}.
Here every entry must keep its residue.

The entries of \(Y\) can be recorded as \(f(a,b,u)\) for
\(a=|X|\), \(b=|Z|\) and \(u=|X\cap Z|\). At fixed \(a,b\in\{0,\ldots,N\}\)
the line of admissible values is
\begin{equation}\label{eq:line}
 u_0=\max(0,a+b-N),\qquad u_0\le u\le\min(a,b),\qquad
 k=\min(a,b)-u_0.
\end{equation}
Lemma~\ref{lem:table} justifies this representation. On each such line put
\(y_i=f(a,b,u_0+i)\) for \(0\le i\le k\). Use every consecutive window of
length \(m+1\), with the convention
\begin{equation}\label{eq:diff}
 D_m(y;h)=\sum_{i=0}^m(-1)^i\binom mi y_{h+i},
 \qquad 0\le h\le k-m.
\end{equation}
For \((\Delta y)_h=y_{h+1}-y_h\), the binomial expansion of the iterated
difference gives \((\Delta^m y)_h=(-1)^mD_m(y;h)\).
The order \(m\) is a positive integer. No condition is imposed by a line with
\(k<m\).

\paragraph{Why take the largest positive gcd?}
A sign window satisfies \(|D_m|\le2^m\), with equality precisely for
alternating signs. If at least one difference is nonzero, the largest
possible gcd is therefore \(2^m\). It forces each window either to
alternate or to have difference zero. The consequence is particularly
simple when \(m+1\) is an odd prime. If both weights belong to
\([m,N-m]\), the \emph{whole line} must be constant or alternating
(Theorem~\ref{thm:windows}), with at least one alternating line
somewhere in the interior. If either weight lies outside this interval
then \(k<m\), so every sign on that line is free. The lifting problem
asks how much rank these free signs can force even when the interior
is so rigid.

\paragraph{Why compare with a harmonic multiplicity?}
Write \(B_i=\binom Ni\), \(B_{-1}=0\), \(S_j=\sum_{0\le i<j} B_i\)
and \(g_i=B_i-B_{i-1}\). In the classical block decomposition of
the Terwilliger algebra of the binary Hamming scheme, the invariant
matrix has a block of order \(N-2j+1\) repeated \(g_j\) times for
\(0\le j\le N/2\)~\cite{S,Sri}.
Thus an invariant lift of rank below \(g_m\) must lose its
degree-\(m\) block entirely when \(2m\le N\)
(Theorem~\ref{thm:harmonic}). We will see that the gcd controls
exactly which moduli allow us to remove \emph{all} blocks from
degree \(m\) on. The remaining blocks can still force rank well
above \(g_m\). For unrestricted lifts we use \(g_m\) as the same
numerical benchmark without assuming a block decomposition.

\begin{definition}\label{def:class}
Let \(\cM_{N,m}\) consist of invariant sign matrices for which all
differences \eqref{eq:diff} are divisible by \(2^m\) and at least one
is nonzero. A \emph{lift} of \(Y\) is an integer matrix \(A\equiv Y\pmod4\)
entry by entry. Write \(\Rf(N,m)\) for the least nonnegative \(r\)
such that every \(Y\in\cM_{N,m}\) has a lift of rational rank at most \(r\).
Define \(\Ri(N,m)\) by requiring the lift also to be invariant.
\end{definition}

Both bounds exist and \(\Rf\le\Ri\), since \(Y\) itself is an invariant
lift. A window occurs precisely when both weights lie in \([m,N-m]\).
Thus the class requires \(2m\le N\), which also suffices by
Lemma~\ref{thm:staircase}. No invertibility condition is imposed.

\begin{theorem}[Harmonic cutoff]\label{thm:cutoff}
Let \(Y\) be \emph{any} invariant integer matrix on subsets of
\([N]\). Allow \(N,m\ge0\) and \(D\in\Z\), interpreting congruence
modulo zero as equality. The following are equivalent.
\begin{enumerate}
\item \(D\) divides every difference \eqref{eq:diff} of \(Y\).
\item Some invariant integer \(A\equiv Y\pmod D\) has
\(\mathcal D_j(A)=0\) for every \(m\le j\le\lfloor N/2\rfloor\),
where \(\mathcal D_j\) is the degree-\(j\) harmonic block over \(\Q\) in \eqref{eq:blocks}.
\end{enumerate}
For positive \(m\), an invariant sign matrix belongs to
\(\cM_{N,m}\) exactly when the integers \(D\) for which this cutoff
is possible are the divisors of \(2^m\).
\end{theorem}

In particular, every member admits the cutoff modulo four when
\(m\ge2\), regardless of primality. In Section~\ref{sec:eight} we
give an input at \((N,m)=(8,4)\) with this property for which
\emph{all} invariant lifts have rank at least \(242\), whereas
\(g_4=14\). Thus the issue for the rank threshold is how much
the lower degrees can cost.

Put
\[
 M_N=N(N-1)+2,\qquad
 \varepsilon_N=\begin{cases}0&N\text{ odd},\\N/2-1&N\text{ even}.\end{cases}
\]

\begin{theorem}[Cost of symmetry at orders one and two]\label{thm:small}
For every \(N\ge4\),
\[
 \Ri(N,2)=M_N,\qquad \Rf(N,2)=M_N-\varepsilon_N.
\]
For \(N\ge2\) both bounds at order one equal \(2^N\).
A single matrix belongs to every \(\cM_{N,m}\) with \(1\le m\le N/2\)
and forces rank at least \(M_N-\varepsilon_N\) for every lift.
\end{theorem}

For example, at \(N=12\) the two least bounds at order two are 134 and
129. To save rank we distinguish two coordinates and share terms across
all rows with the same weight. To prove that preserving symmetry really
costs rank we construct an input whose constant and linear harmonic
blocks cannot both be made small. Higher harmonics cannot compensate
for this obstruction.

Can the cost persist beyond order two? The answer is already
positive at the shortest length admitting a window of order four.

\begin{theorem}[A higher-order cost]\label{thm:eight}
At length eight and order four,
\[
 \Rf(8,4)\le239<242=\Ri(8,4).
\]
\end{theorem}

Thus the two least rank bounds differ by at least three.
Section~\ref{sec:eight} explains how to force 242 with a single input.
The saving on the unrestricted side must work for \emph{every} input.
We exploit the symmetry of each input under just three permutations
to bound a binary rank, then lift a factorization that may break
the symmetry. We do not determine the exact value of \(\Rf(8,4)\).

\paragraph{When do the two minima cross the threshold?}
In statements common to both, \(R\) may denote either \(\Ri\)
or \(\Rf\). We first treat the shortest composite window length.

\begin{theorem}[Windows of length four]\label{thm:cubic}
For \(N\ge6\),
\[
 R(N,3)>g_3\quad(6\le N\le33),\qquad R(N,3)<g_3\quad(N\ge34).
\]
For \(N\ge15\), with \(C_N=5N^2-13N+2\),
\[
 C_N-\ind_{\{N\text{ even}\}}(4N+N/2-5)
 \ \le\ \Rf(N,3)\ \le\ \Ri(N,3)\ \le\ C_N .
\]
In particular both bounds equal \(C_N\) for odd \(N\ge15\).
\end{theorem}

The window \((1,-1,-1,1)\) has third difference zero. It supplies
a quadratic term in a lift, yet cannot extend by even one sign while
preserving divisibility. Section~\ref{sec:cubic} uses both facts.
When \(m+1\) is an odd prime all admissible windows are constant or
alternating. The complexity then lies in the lines too short to
contain a window. Define
\begin{equation}\label{eq:delta}
 \delta=\delta(N,m)=N^2+3N-8m(N-m+1).
\end{equation}

\begin{theorem}[Exact comparison]\label{thm:exact}
Suppose \(2m\le N\) and \(m+1\) is prime. Then
\[
\begin{aligned}
 R(N,m)<g_m &\ \Longleftrightarrow\ m\ge4\ \text{and}\ \delta>0,\\
 R(N,m)>g_m &\ \Longleftrightarrow\ m\le2\ \text{or}\ \delta\le0.
\end{aligned}
\]
In the second case, one \(Y\in\cM_{N,m}\) forces rank above \(g_m\)
for every integer approximant modulo four, even without invariance.
\end{theorem}

At order two \(\delta>0\) already for every \(N\ge12\), whereas both
bounds always exceed \(g_2\). For larger prime windows we locate
the crossing by estimating both bounds in a common interval.

\begin{theorem}[Uniform estimates]\label{thm:main}
For \(m\ge1\) and \(4m\le N\) put
\(E_{N,m}=(N-4m)N-\ind_{\{N\text{ even}\}}(N-4m)/2\).
A single matrix in \(\cM_{N,m}\) forces every lift to have rank at least
\(4S_m+N-2m-1+E_{N,m}\). If \(m+1\) is an odd prime, then
\[
 4S_m+N-2m-1+E_{N,m}\ \le\ \Rf\ \le\ \Ri
 \ \le\ 4S_m+(N-4m+3)N-2 .
\]
The width is \(2N+2m-1+\ind_{\{N\text{ even}\}}(N-4m)/2\).
\end{theorem}

Theorem~\ref{thm:upper} gives an estimate at every binary precision.
The term \(4S_m\) reflects the rows and columns at the two ends of
the range of weights. Four inclusion matrices on these words force
the same term in the lower bound. For the comparison alone, when
\(4m\le N\) and \(m+1\) is an odd prime, the coarser interval
\begin{equation}\label{eq:budget}
 4S_m+N-2m-1 \ \le\ R(N,m)\ \le\ 4S_m+(N-2m+1)(N+1)
\end{equation}
suffices. Section~\ref{sec:transition} separates it from \(g_m\)
for \(m\ge4\), including when \(\delta=0\). For these prime windows
Corollary~\ref{thm:critical} places \(R\) below \(g_m\) when
\(m\le\ac N\) and above it when \(m\ge\ac N+1\), with
\(\ac=(2-\sqrt2)/4\). The exact test in Theorem~\ref{thm:exact}
also decides the intervening range.

\section{Weight tables and sign windows}\label{sec:windows}

\begin{lemma}\label{lem:table}
The triples in \eqref{eq:line} index exactly the simultaneous permutation
orbits of pairs of words. In particular, an invariant sign matrix has a
unique sign table on this domain, and every such table gives an invariant
sign matrix.
\end{lemma}
\begin{proof}
The bounds follow from \(|X\cup Z|\le N\) and \(X\cap Z\subseteq X,Z\).
To realize a triple, choose \(X\) of size \(a\), then take \(u\) elements
of \(X\) and \(b-u\) of its complement to make \(Z\).
The four membership patterns \(11,10,01,00\) have respective sizes
\(u,a-u,b-u,N-a-b+u\). For two pairs with the same triple,
match each of the four parts by a bijection. Together these bijections
give a permutation. Conversely a permutation preserves the three sizes.
The matrix entry on each orbit thus defines the required table.
\end{proof}

\begin{lemma}\label{lem:bound}
For \(m\ge0\) and signs \(a_0,\ldots,a_m\), one has
\[
 |D_m(a;0)|\le 2^m,
 \qquad |D_m(a;0)|=2^m
 \ \Longleftrightarrow\ a_i=(-1)^i a_0\quad(0\le i\le m).
\]
\end{lemma}
\begin{proof}
For either sign \(s\), every term of \(sD_m(a;0)\) is at most
\(\binom mi\). These upper bounds sum to \(2^m\) and each is positive,
so equality holds precisely when \(a_i=(-1)^i s\) for every \(i\).
The term at \(i=0\) forces \(s=a_0\).
\end{proof}

Figure~\ref{fig:windows} illustrates how a sign change affects the last
difference. In the triangle on the right the center sign disagrees with the
alternating pattern.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.92cm,y=0.55cm,every node/.style={font=\small}]
\foreach \x/\title in {0/Alternating,7/Center reversed}{
  \node[font=\small\bfseries] at (\x+2,1) {\title};
  \foreach \r in {1,...,4}{
    \foreach \i in {\r,...,4}{
      \draw[black!55] (\x+\i-0.5*\r-0.5,-\r+1) --
        (\x+\i-0.5*\r,-\r) -- (\x+\i-0.5*\r+0.5,-\r+1);
    }
  }
}
\foreach \r/\values in {0/{1,-1,1,-1,1},1/{-2,2,-2,2},2/{4,-4,4},3/{-8,8},4/{16}}{
  \foreach \a [count=\i from 0] in \values
    \node[fill=white,inner sep=1.3pt] at (\i+0.5*\r,-\r) {\(\a\)};
}
\foreach \r/\values in {0/{1,-1,-1,-1,1},1/{-2,0,0,2},2/{2,0,2},3/{-2,2},4/{4}}{
  \foreach \a [count=\i from 0] in \values
    \node[fill=white,inner sep=1.3pt] at (7+\i+0.5*\r,-\r) {\(\a\)};
}
\draw[ink,thick] (9,0) ellipse (0.35 and 0.45);
\end{tikzpicture}
\caption{Forward differences for \(m=4\), with the sign convention
explained after \eqref{eq:diff}. Each entry below the top row is its
upper right parent minus its upper left parent. The circled sign change
reduces the fourth difference from \(16\) to \(4\).}
\label{fig:windows}
\end{figure}

\begin{lemma}\label{lem:gcd}
For an invariant sign matrix with a nonzero window difference, every common divisor has
absolute value at most \(2^m\). For \(Y\in\cM_{N,m}\), an integer divides
all window differences if and only if it divides \(2^m\).
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:bound} to a nonzero window. Under the divisibility
condition its absolute value must equal \(2^m\), which proves both
directions of the divisibility assertion.
\end{proof}

Our zero-difference calculation follows the proof of
von zur Gathen and Roche~\cite[Theorem~2.6]{GR}. Their equation~(2.3)
uses a sequence with entries in \(\{0,1\}\).
Iona\c{s}cu~\cite[Theorem~3]{I} gives the binomial bisection version.
We apply this result to consecutive windows on a line.

\begin{lemma}[Prime window]\label{lem:prime}
Let \(p=m+1\) be prime. For \(0\le i\le m\),
\((-1)^i\binom mi\equiv1\pmod p\). If \(p\) is odd, a sign window of length \(p\) has zero \(m\)-th difference precisely when it is constant.
\end{lemma}
\begin{proof}
Starting at \(i=0\), use
\(\binom mi+\binom m{i+1}=\binom p{i+1}\equiv0\pmod p\) for \(i<m\).
Now suppose \(p\) is odd. If the difference is zero, the sum of the signs vanishes modulo \(p\).
With \(t\) negative signs this gives \(p\mid p-2t\), so \(t=0\) or \(p\).
A constant window has zero difference by the alternating binomial sum.
\end{proof}

\begin{theorem}\label{thm:windows}
Suppose \(m+1\) is an odd prime and \(k\ge m\). On a sign line
\(y_0,\ldots,y_k\), all differences \eqref{eq:diff} are divisible by
\(2^m\) if and only if
\(y_i=s^i y_0\) for some \(s\in\{1,-1\}\) and every \(0\le i\le k\).
\end{theorem}
\begin{proof}
Each difference is zero or has absolute value \(2^m\). The two window
types are constant and alternating by Lemmas~\ref{lem:bound}
and~\ref{lem:prime}. Adjacent windows share \(m\ge2\) signs.
The first two signs of the overlap determine the same multiplier \(s\)
in both windows. Starting with the initial window, this determines each
new sign. Conversely every window on such a line is constant or
alternating, so its difference has the required divisibility.
This converse holds for every \(m>0\), by the alternating binomial
sum and Lemma~\ref{lem:bound}.
\end{proof}

\paragraph{Composite windows.}
The zero-difference assertion fails at \(m=3\) and \(m=8\). For example,
\((1,-1,-1,1)\) and \((1,1,-1,1,1,-1,-1,1,1)\), respectively, give
zero by substitution in \eqref{eq:diff}. Neither sequence has period two.
The first example leads to Theorem~\ref{thm:cubic}.

\section{Harmonic blocks and integral coefficients}\label{sec:harmonic}

The block sizes and multiplicities for the Boolean lattice are classical.
Schrijver~\cite[Section~II, Theorem~1]{S} gives an explicit block
diagonalization in the basis of intersection relations.
Srinivasan~\cite[Section~2, Lemma~2.1 and Theorem~2.2]{Sri}
identifies the commutant of the permutation action and derives
the decomposition from orthogonal chains. For lifts, we need to keep track of \emph{integral} coefficients
before taking ranks over \(\Q\). We give the calculation in a binomial
basis. Rescaling each block on both sides allows us to recover the
coefficients by scalar triangular elimination.

Put \(d=\lfloor N/2\rfloor\) and \(H_i=[i,N-i]\cap\Z\).
In \eqref{eq:line}, \(k=\min(a,b,N-a,N-b)\).
Use matrices indexed by all weights, padding zeros outside the stated
sets of rows and columns.

\begin{lemma}[Interpolation]\label{lem:interpolation}
Every invariant integer matrix \(A\) has a representation
\begin{equation}\label{eq:coeff}
 A_{X,Z}=\sum_{i=0}^d C_i(a,b)\binom ui,\qquad
 C_i\in\Z^{(N+1)\times(N+1)},\qquad
 \operatorname{supp} C_i\subseteq H_i\times H_i .
\end{equation}
If \(N\ge2\) and \(A_{X,Z}\equiv P(a,b)+Q(a,b)u\pmod D\) with
integer \(P,Q\) and \(Q\) supported on \(H_1\times H_1\), the coefficients
can be chosen congruent to \(P,Q,0,\ldots,0\), respectively.
\end{lemma}
\begin{proof}
On an interval of integers \([l,l+k]\) interpolate the first differences
by induction using \(\binom ui\) for \(0\le i<k\). Replacing
\(\binom ui\) by \(\binom u{i+1}\) gives an antiderivative by Pascal's
identity. Add a constant to match the first value. For \(k=0\) only
the constant is needed. The degree bound gives the support in
\eqref{eq:coeff}. For the congruence interpolate the invariant integer
quotient after subtracting the given affine expression and dividing
by \(D\), then multiply back and add that expression. If \(D=0\)
the affine expression itself suffices.
\end{proof}

Write \(Z_i(a,b)=\binom ai C_i(a,b)\binom bi\). The weight
indices of each smaller block below are \(H_j\).
\begin{theorem}[Rank formula]\label{thm:harmonic}
For any rational matrix represented as in \eqref{eq:coeff} with rational
coefficients, define
\begin{equation}\label{eq:blocks}
 \mathcal D_j=\sum_{i=j}^d\frac{\binom ij^{\!2}}{\binom{N-2j}{i-j}}Z_i,
 \qquad r_j=\rk_{\Q}\mathcal D_j.
\end{equation}
Then
\[
 \rk_{\Q} A=\sum_{j=0}^d g_jr_j,\qquad r_j\le N-2j+1.
\]
In particular, if \(1\le m\le d\) and \(\rk_{\Q} A<g_m\), then \(\mathcal D_m=0\).
\end{theorem}
\begin{proof}
Let \(L_{a,i}\) have rows indexed by \(a\)-sets and columns by \(i\)-sets,
with entries indicating containment of the column in the row.
Thus \(L_{a,i}L_{b,i}^{\mathsf T}\) has entries \(\binom ui\), and
\(L_{a,i}L_{i,j}=\binom{a-j}{i-j}L_{a,j}\) for \(j\le i\le a\).
Take \(g_j\) independent columns \(F_j\) in the kernel of
\(L_{j,j-1}^{\mathsf T}\), possible by the dimension bound, taking \(F_0=(1)\).
The second product identity gives \(L_{j,k}^{\mathsf T}F_j=0\) for \(k<j\).

For \(i+j\le N\), counting common supersets and using Vandermonde's
identity gives
\[
 L_{b,i}^{\mathsf T}L_{b,j}=\sum_{k=0}^{N-b}
 \binom{N-i-j}{N-b-k} L_{i,k} L_{j,k}^{\mathsf T}.
\]
Indeed the entry at \(I,J\) counts
\(\binom{N-i-j+|I\cap J|}{N-b}\) supersets.
After multiplication by \(F_j\) only \(k=j\) can contribute.
Thus for \(b\in H_j\),
\[
 L_{b,i}^{\mathsf T}L_{b,j} F_j=\binom{N-i-j}{N-b-j} L_{i,j}F_j .
\]
At \(i=j\) this gives a positive multiple of \(F_j^{\mathsf T}F_j\)
for the Gram matrix of \(L_{b,j}F_j\), proving independence.
For \(i<j\) the product vanishes, so the families at different degrees
are orthogonal. On layer \(b\) their total dimension is
\(\sum_{j\le\min(b,N-b)}g_j=B_b\), by telescoping and binomial symmetry.

In these bases the matrix acts separately on each column index of
\(F_j\), with the same weight matrix for all \(g_j\) columns. By the
two product calculations this matrix has entries
\[
 \sum_{i=j}^d C_i(a,b)
 \binom{N-i-j}{N-b-j}\binom{a-j}{i-j}.
\]
Terms with \(a,b\) outside the support for \(i\) are understood to
vanish. Multiplying row \(a\) by \(\binom aj\) and column \(b\)
by \(\binom bj/\binom{N-2j}{b-j}\) gives \eqref{eq:blocks}, by cancellation
of factorials. These factors are nonzero on \(H_j\), so the ranks are
unchanged. Summing the ranks proves all the assertions.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cutoff}]
We pass through the integer coefficients rather than reducing
the rational blocks modulo \(D\). Consider \emph{any} invariant
integer \(A\equiv Y\pmod D\), initially \(A=Y\), and any expansion
\eqref{eq:coeff}. We claim that the differences of \(Y\) are
all divisible by \(D\) if and only if
\begin{equation}\label{eq:coeff-cutoff}
 D\mid C_i(a,b)\qquad(i\ge m,\ 0\le a,b\le N).
\end{equation}
Congruence lets us test the differences on \(A\).
Fix a line of width \(k\). The coefficients with \(i>k\) are zero
by support, so when \(k<m\) both tests are automatic. Otherwise
Pascal's identity gives the forward differences
\[
 \Delta^m A(u_0+h)=
 \sum_{i=0}^{k-m} C_{i+m}(a,b)\binom{u_0+h}{i},
 \qquad 0\le h\le k-m.
\]
On any consecutive interval of \(s+1\) integers starting at
\(u_0\ge0\), divisibility of the values of a sum
\(\sum_{i=0}^s c_i\binom ui\) implies divisibility of every
coefficient. Indeed first differences shift \(c_1,\ldots,c_s\)
down by one degree, so induction gives divisibility of all these
coefficients. Subtract their contributions at the first point to
recover \(c_0\). This also handles \(s=0\), and the reverse
implication is immediate. This proves \eqref{eq:coeff-cutoff}
even when \(u_0\ne0\).

Now \eqref{eq:blocks} is triangular with diagonal one in the \(Z_i\).
Descending from \(d\) shows that vanishing of all \(\mathcal D_j\)
for \(j\ge m\) is equivalent to vanishing of all \(Z_i\) for
\(i\ge m\). On the support of each \(C_i\), the two binomial factors
in \(Z_i\) are nonzero. Thus exactly the same tail of the \(C_i\)
must vanish. This proves necessity. For sufficiency take \(A=Y\)
in \eqref{eq:coeff-cutoff} and delete those terms in
\eqref{eq:coeff}. The result is integral, invariant and still
congruent to \(Y\). When \(m=0\) the deletion leaves the zero
matrix. When \(2m>N\) there are no windows and no blocks to delete.

For signs, Lemma~\ref{lem:gcd} gives the stated set of divisors
for members of the class. Conversely, this set contains \(2^m\)
and excludes zero. The first fact gives divisibility and the second
ensures that at least one window has nonzero difference.
\end{proof}

\begin{proposition}[Affine reduction]\label{prop:affine}
For \(N\ge8\), the affine truncation \(A'_{X,Z}=C_0(a,b)+C_1(a,b)u\)
of \eqref{eq:coeff} satisfies
\[
 \rk_{\Q} A' + \sum_{j=2}^d (g_j-N)r_j\le \rk_{\Q} A,\qquad g_j\ge N\quad(2\le j\le d).
\]
Under the congruence hypothesis in Lemma~\ref{lem:interpolation}
any invariant integer lift can therefore be replaced by an invariant
affine integer lift at no extra rank.
\end{proposition}
\begin{proof}
Write \(L(a,b)=C_0(a,b)+(ab/N)C_1(a,b)\). The affine matrix has rank
\(\rk L+(N-1)\rk C_1\) by Theorem~\ref{thm:harmonic}, since
\(Z_1\) has the rank of \(C_1\). The coefficient of \(Z_j\) in
\(\mathcal D_j\) is one. Eliminating successively in \eqref{eq:blocks} therefore
expresses any linear combination of \(Z_2,\ldots,Z_d\) as a linear
combination of \(\mathcal D_2,\ldots,\mathcal D_d\). Apply rank subadditivity to
\(\mathcal D_0-L\) and \(\mathcal D_1-Z_1\) to obtain
\begin{equation}\label{eq:loss}
 \rk L\le r_0+\sum_{j=2}^d r_j,\qquad
 \rk C_1\le r_1+\sum_{j=2}^d r_j .
\end{equation}
These inequalities need only \(N\ge2\).

For \(N\ge8\), \(2\le j\le d\), one has \(g_j\ge N+(N\bmod 2)\).
At \(N=8\) the three values are \(20,28,14\). In passing from \(N\)
to \(N+1\) each existing \(g_j\) gains \(g_{j-1}\) by Pascal's
identity, at least two since \(g_1=N-1\) and the other cases follow
by induction. A new middle degree when \(N+1\) is even has multiplicity
equal to the preceding middle multiplicity at the odd length \(N\),
by symmetry and Pascal's identity. This proves the claim.
The two sums in \eqref{eq:loss} cost at most \(N\sum_{j=2}^d r_j\)
in the affine rank formula. Subtract this from \(\sum_{j=2}^d g_jr_j\)
and apply Lemma~\ref{lem:interpolation} for the last assertion.
\end{proof}

\section{An invariant approximation at every binary precision}\label{sec:upper}
Call a weight interior if it belongs to \(H=[m,N-m]\cap\Z\).
For \(0\le a,b\le N\), the inequality \(k\ge m\) in \eqref{eq:line}
is equivalent to \(a,b\in H\), by considering whether \(a+b\le N\).
Suppose now that \(m+1\) is an odd prime and that every difference
\eqref{eq:diff} of the invariant sign matrix \(Y\) is divisible by
\(2^m\). On each interior line, Theorem~\ref{thm:windows} then gives
\begin{equation}\label{eq:mode}
 f(a,b,u)=c_{ab}s_{ab}^{\,u},\qquad
 s_{ab}=y_0y_1,\qquad c_{ab}=s_{ab}^{\,u_0}y_0.
\end{equation}
The line starts at \(u_0\), so \(s_{ab}^{u_0}\) accounts for the change
from index \(i\) to intersection size \(u=u_0+i\), using
\(s_{ab}^{2u_0}=1\). The prime \(m+1\) enters the classification of
signs. The approximation moduli are powers of two.

\begin{lemma}\label{lem:volume}
There are \(S_j\) words of weight below \(j\). If \(M\) and \(L\)
are rational matrices of the same size, then
\(\rk(M+L)\le\rk M+\rk L\).
\end{lemma}
\begin{proof}
Partition the words by weight \(i<j\) and count the \(i\)-subsets.
For the second assertion, the image of the sum is contained in
the sum of the two images, of dimension at most the sum of their dimensions.
\end{proof}

\begin{lemma}\label{lem:truncation}
For a sign \(s\), a nonnegative integer \(j\), and \(V\subseteq[N]\), define
\(T_j(s,u)=\sum_{0\le i\le u,\ i<j}\binom ui(s-1)^i\). Then
\[
 s^{|V|}\equiv T_j(s,|V|)
 =\sum_{\substack{I\subseteq V\\|I|<j}}(s-1)^{|I|}
 \pmod{2^j}.
\]
\end{lemma}
\begin{proof}
Expand \(\prod_{x\in V}(1+(s-1))\) over subsets. Each term with
\(|I|\ge j\) is divisible by \(2^j\), since \(2\mid s-1\).
Grouping the remaining terms by cardinality gives the identity.
\end{proof}

\begin{theorem}[Binary precision]\label{thm:upper}
Suppose \(m+1\) is an odd prime and \(2m\le N\). Let \(Y\) be an
invariant sign matrix with all differences \eqref{eq:diff} divisible
by \(2^m\), possibly all zero. For \(j\ge1\) set \(t=\min(j-1,d)\)
with \(d=\lfloor N/2\rfloor\).
There is an invariant integer matrix \(A\equiv Y\pmod{2^j}\) with
\begin{equation}\label{eq:upper}
\begin{aligned}
 \rk_{\Q} A
 &\le (N-2t+1)B_t + 2S_t
       +4\sum_{i=t+1}^d g_i\max(m-i,0)\\
 &\le 4S_m+(N-2m+1)B_t.
\end{aligned}
\end{equation}
At \(j=2\) the first bound equals \(4S_m+(N-4m+3)N-2\).
\end{theorem}
\begin{proof}
Keep \(Y\) wherever either weight lies outside \(H\). On the interior
use \(c_{ab}T_j(s_{ab},u)\), which has the right congruence by
Lemma~\ref{lem:truncation}. In \eqref{eq:coeff} use these binomial
coefficients directly if the width \(k\) is at least \(j-1\).
For smaller widths interpolate as in Lemma~\ref{lem:interpolation}.
Thus on interior weight pairs \(C_i=0\) for \(i>t\).

For \(i>t\) the block \(\mathcal D_i\) has the same vanishing property.
Among its weights \(H_i\), at most \(2\max(m-i,0)\) are outside
\(H\). Splitting the block into the rows there and the remaining
parts of the columns there gives \(r_i\le4\max(m-i,0)\).
For \(i\le t\) use full block sizes. Their contribution is bounded by
\[
 \sum_{i=0}^t g_i(N-2i+1)=(N-2t+1)B_t+2S_t .
\]
This proves the first inequality. For \(t\le m\) the sum over \(i>t\)
in \eqref{eq:upper}, before multiplication by four, telescopes to
\(S_m-S_t-(m-t)B_t\). This gives the second inequality and the value
at \(j=2\). For \(t\ge m\) the sum vanishes and
\(S_t\le S_m+(t-m)B_t\) by monotonicity up to the middle layer.
\end{proof}

A direct count instead gives the convenient estimate
\(4S_m+(N-2m+1)S_j\), also at \(j=0\).
Indeed, outside the interior use the extreme rows and columns, each
family of size \(2S_m\). On the interior factor the truncated sum through
indices \((a,I)\) with \(a\in H\), \(|I|<j\). The row factor is
\(\ind_{\{|X|=a,\ I\subseteq X\}}\) and the column factor is
\(c_{ab}(s_{ab}-1)^{|I|}\ind_{\{I\subseteq Z,\ b\in H\}}\).
The single binomial coefficient in \eqref{eq:upper}
requires the cap on \(t\). At \(N=8,m=2,j=10\), using \(B_9=0\)
would give 36. The simultaneous witness of Theorem~\ref{thm:small}
requires at least 55 even modulo four.

\begin{lemma}[Affine approximation]\label{lem:affine}
At order two and \(N\ge4\), every invariant sign matrix satisfying
the divisibility condition has an invariant lift \(p_{ab}+q_{ab}u\) with even
\(q_{ab}\) and rank at most \(M_N\).
\end{lemma}
\begin{proof}
At order two every line admits a representation \(cs^u\) with \(s=\pm1\).
For \(k\ge2\) use Theorem~\ref{thm:windows}. For \(k=1\) take
\(s=y_0y_1,\ c=s^{u_0}y_0\), and for \(k=0\) take \(s=1,\ c=y_0\).
Write \(x_i=\ind_{\{i\in X\}}\) and \(z_i=\ind_{\{i\in Z\}}\).
Since \(T_2(s,u)=1+(s-1)u\), at each positive row weight \(a\)
factor the affine lift as
\[
 p_{ab}+q_{ab}u
   =\sum_{i=1}^N x_i\left(\frac{p_{ab}}{a}+q_{ab}z_i\right),
 \qquad p_{ab}=c_{ab},\quad q_{ab}=c_{ab}(s_{ab}-1).
\]
This uses at most \(N\) indices per weight because \(\sum_i x_i=a\).
Only the two rows of weights zero and \(N\) need separate treatment.
The fractions occur solely in the rank estimate.
\end{proof}

\section{Rank obstructions modulo four}\label{sec:lower}

\subsection{Lifting a binary rank test}
We restrict a putative approximant to selected rows and columns.
The following lemmas explain the order of operations. For an integer
matrix \(M\) write \(\overline M\) for its reduction over \(\F_2\).

\begin{lemma}\label{lem:lift}
If binary matrices \(L,R\) satisfy \(L\overline M R=I_d\), then
\(\rk_{\Q} M\ge d\).
\end{lemma}
\begin{proof}
Lift the entries of \(L,R\) to \(0,1\) in \(\Z\). The product with \(M\)
between these lifts has determinant one modulo two. Its determinant is
therefore nonzero over \(\Q\), and multiplication on either side cannot
increase rank.
\end{proof}

\begin{lemma}\label{lem:anchor}
Suppose \(M\) has a last row and last column congruent to one modulo four
and that its remaining rectangle is congruent to \(J-2B\) modulo four,
where \(J\) denotes the all-ones matrix and \(B\) is integral.
If \(L\overline B R=I_d\) over \(\F_2\), then \(\rk_{\Q} M\ge d+1\).
\end{lemma}
\begin{proof}
For each row \(i\) except the last, replace \(M_i\) by
\((M_{\rm last}-M_i)/2\). Keep the last row unchanged.
This is left multiplication over \(\Q\). The differences are even, so the
result \(M'\) is integral. The congruences modulo four now give
\[
 \overline{M'}=
 \begin{pmatrix}\overline B&0\\ e&1\end{pmatrix},\qquad
 \begin{pmatrix}L&0\\0&1\end{pmatrix}
 \overline{M'}
 \begin{pmatrix}R&0\\-eR&1\end{pmatrix}=I_{d+1},
\]
where \(e\) is the row of ones. Apply Lemma~\ref{lem:lift} to \(M'\).
Since left multiplication cannot increase rank, the same lower bound
holds for \(M\).
\end{proof}

\subsection{Two diagonal constructions}\label{sec:diagonal}

For a first bound we seek a submatrix of the form \(J-2I_d\) bordered by a row and
column of ones. Lemma~\ref{lem:anchor} then gives rank at least
\(d+1\) for every integer approximant modulo four, by taking
\(L=R=I_d\).

\begin{lemma}\label{thm:staircase}
For each \(N\ge2\) one matrix \(Y\) belongs to \(\cM_{N,m}\)
simultaneously for every \(1\le m\le N/2\). Every integer matrix
\(A\equiv Y\pmod4\) has \(\rk_{\Q}A\ge B_2+N+1\).
For \(m=1,2\) this exceeds \(g_m\).
\end{lemma}
\begin{proof}
At equal positive weights \(a=b\) put \(Y_{X,Z}=(-1)^{a-1+u}\), and
put one elsewhere. Every line is alternating or constant, and the
line at \((m,m)\) has \(u_0=0,\ k=m\) and alternates.
The converse argument in Theorem~\ref{thm:windows} works for
all \(m>0\) and gives divisibility. Lemma~\ref{lem:bound} gives
a nonzero difference.

For \(1\le i\le N\) take the words
\[
 X_{i,j}=\{i+1,\ldots,N\}\cup\{j\},\qquad 1\le j\le i,
\]
as both rows and columns. Distinct values of \(i\) give different
weights. At fixed \(i\), the weight is \(a=N-i+1\) and the intersection
size of two such words is \(a-1\) unless they coincide. The entries
are therefore negative exactly on the diagonal. There are
\(\sum_{i=1}^N i=B_2+N\) indices. The empty word supplies the border.
At the two small orders use \(g_1=N-1\) and \(g_2=B_2-N\), respectively.
\end{proof}

\begin{remark}\label{cor:order}
At order two this already gives \(R(N,2)\ge g_2+2N+1\).
For \(N\ge12\), \(\delta(N,2)=(N-12)(N-1)+4>0\), while direct
substitution gives \(\delta(N,2)\le0\) for \(4\le N<12\).
\end{remark}

\subsection{Using entire layers}\label{sec:layers}
The proof of Lemma~\ref{thm:staircase} only uses \(i\) words
from layer \(N-i+1\). Using the whole layer will match the
unrestricted upper bound. For \(1\le a<N\) write
\[
 d_a=N-\ind_{\{N\text{ even and }a\text{ even}\}}.
\]

Ducey et al.~\cite[Section~1, Theorem~1.7]{D} study integral forms
for subset intersection relations at fixed weights. Here we need
a binary compression for an affine combination of such relations.

\begin{lemma}\label{lem:layer}
Fix \(1\le a<N\). On the words of weight \(a\) put
\(P_a(X,Z)=a-1+|X\cap Z|\). There are binary matrices \(L_a,R_a\)
with \(L_a\overline P_a R_a=I_{d_a}\).
\end{lemma}
\begin{proof}
Work in \(\F_2\) with \(z_i=\ind_{\{i\in Z\}}\). View the rows as functions of \(Z\).
For distinct \(i,j\), choose \(a-1\) elements outside \(\{i,j\}\).
Adjoining \(i\) or \(j\) gives two rows whose difference is \(z_i-z_j\).
Fix \(j\). From any row \(X\) subtract \(\sum_{i\in X}(z_i-z_j)\)
to get \(a-1+az_j\).

For odd \(a\) this gives all \(z_j\), whose sum is one.
For even \(a\) it gives the constant one. If also \(N\) is odd,
summing \(z_j-z_i\) over all \(i\) gives \(Nz_j-a=z_j\).
Thus unless both parameters are even we may take the constant one
and \(z_1,\ldots,z_{N-1}\) in the row space. If both are even take
one and the \(N-2\) differences \(z_i-z_N\) with \(1\le i\le N-2\).

Each list is independent. In a linear relation, exchange \(i\) with
\(N\) in the first case or \(N-1\) in the second, keeping the other
\(a-1\) elements of the column word fixed. Subtracting the evaluations
isolates the coefficient indexed by \(i\), since the second exchange
leaves \(z_N\) fixed. Evaluating at any word of weight \(a\) then kills
the constant coefficient.
Write these rows as \(L_a\overline P_a\) and take a right inverse.
\end{proof}

\begin{lemma}\label{lem:extend}
Suppose a sign matrix \(Y\) contains the rectangle \(J-2B\)
bordered by ones at a common word, with \(L\overline B R=I_d\).
Append whole layers \(a\in W\subseteq\{1,\ldots,N-1\}\)
as rows and columns. Suppose each appended diagonal block has
entries \((-1)^{a-1+u}\) and every other entry in this extension
meeting an appended row or column is one.
Then every integer matrix \(A\equiv Y\pmod4\) has rational rank at least
\(d+1+\sum_{a\in W}d_a\).
\end{lemma}
\begin{proof}
For \(h=a-1+u\) take an \(h\)-set in Lemma~\ref{lem:truncation}
on a sufficiently large ground set. At \(j=2\) this gives
\((-1)^h\equiv1-2h\pmod4\), so we can extend \(B\) by the direct sum
of the \(P_a\) in the congruence.
Use the corresponding direct sums of compression matrices from
Lemma~\ref{lem:layer} and apply Lemma~\ref{lem:anchor}, retaining the border.
\end{proof}

\begin{proof}[Order one and the simultaneous lower bound in Theorem~\ref{thm:small}]
At order one, set the diagonal entries at nonempty words to \(-1\)
and all others to one.
The test \(0<a=b=u\) defines these positions, so the matrix is invariant.
Every first difference is even, and the line at \((1,1)\) is \(1,-1\).
The nonempty words give \(J-2I\) of size \(2^N-1\), bordered by the
empty word. Lemma~\ref{lem:anchor} forces full rational rank for
every integer approximant modulo four. The matrix itself gives
the column-count bound, as for every member of the class.

Now take the single matrix of Lemma~\ref{thm:staircase}.
Start with the full word, whose diagonal entry is \(-1\), and the
empty word as border. Append all layers \(1\le a<N\).
Lemma~\ref{lem:extend} gives rank at least
\[
 2+\sum_{a=1}^{N-1}d_a=M_N-\varepsilon_N .
\]
Indeed for \(n\ge0\), summing through \(a=n\) gives
\(nN-\ind_{\{N\text{ even}\}}\lfloor n/2\rfloor\), by induction on \(n\).
\end{proof}

\section{Why symmetry costs rank at order two}\label{sec:symmetry}

\subsection{An unrestricted lift at even lengths}
Let \(N\ge4\) be even. Fix distinct coordinates \(k,l\) and use the
indicator variables \(x_i,z_i\) of Lemma~\ref{lem:affine}. Expanding
the products gives
\begin{equation}\label{eq:centering}
 u=az_l+x_kb-Nx_kz_l+\sum_{i\ne k,l}(x_i-x_k)(z_i-z_l).
\end{equation}
The missing summands are zero. In the affine lift \(p_{ab}+q_{ab}u\)
the slope is even, so we may drop \(-Nx_kz_l\) and replace \(b\)
in \(x_kb\) by its parity without changing the residues modulo four.

The term \(p_{ab}+q_{ab}az_l\) needs at most \(N+1\) rank-one
summands, one for each row weight \(a\). The sum in
\eqref{eq:centering}, multiplied by \(q_{ab}\), needs \(N-2\) summands
per proper positive row weight, since \(x_i-x_k\) vanishes on the
empty and full words. Finally \(q_{ab}x_k\ind_{\{b\text{ odd}\}}\)
needs only one summand per odd column weight. In each count, after
fixing the specified weight, the two factors depend on separate
words. Thus the rank is at most
\[
 (N+1)+(N-1)(N-2)+N/2=M_N-\varepsilon_N.
\]
The simultaneous lower bound now proves the unrestricted formula.
At odd lengths the simultaneous bound and Lemma~\ref{lem:affine}
already give both equalities.

\subsection{An input forcing both affine blocks}
For even \(N\ge4\), the natural denominator in
\(L(a,b)=C_0(a,b)+(ab/N)C_1(a,b)\) prevents a direct reduction modulo two.
We split its powers of two between rows and columns. Write
\(N=pqn\) with \(n\) odd, \(p>0\) and \(q=p\) or \(2p\), taking
\(p=q=2\) at \(N=4\). This is possible by successively removing factors of
four and assigning one factor of two to each of \(p,q\), putting any
remaining factor of two in \(q\).
Write
\[
 x_p(a)=a/\gcd(a,p),\qquad y_p(a)=p/\gcd(a,p)
\]
and similarly for \(q\). If \(x_p(a)\) is even, \(y_p(a),y_q(a)\)
are odd. If \(x_p(a)\) is odd, so is \(x_q(a)\). Indeed, passing
from denominator \(p\) to \(2p\) either halves the reduced numerator
when even or doubles the reduced denominator when the numerator is odd.

Take \(P_{ab}=1\) when \(a=b>0\) and \(x_p(a)\) is even, and zero
otherwise. Let \(Q\) be the identity on \(H_1\) extended by zeros.
At \(N=4\) replace its corner on weights \(1,2\) by
\(\left(\begin{smallmatrix}0&1\\1&1\end{smallmatrix}\right)\).
Set
\begin{equation}\label{eq:symmetry}
 Y_{X,Z}=(-1)^{P_{ab}+Q_{ab}u}.
\end{equation}
Every line is constant or alternating and the line at \((2,2)\)
alternates, so \(Y\in\cM_{N,2}\). For any invariant lift choose
coefficients by Lemma~\ref{lem:interpolation}, using
\[
 C_0\equiv J-2P,\qquad C_1\equiv-2Q,\qquad
 C_i\equiv0\quad(i\ge2)\pmod4 .
\]

\begin{lemma}\label{lem:mean}
For these coefficients \(\rk_{\Q} C_1=N-1\) and \(\rk_{\Q} L=N+1\).
\end{lemma}
\begin{proof}
On \(H_1\), reduction of \(C_1/2\) gives the invertible block of \(Q\).
For the other rank, scale rows and columns to form the integer matrix
\[
 T_{ab}=n y_p(a)y_q(b)L(a,b)
       =n y_p(a)y_q(b)C_0(a,b)+x_p(a)x_q(b)C_1(a,b).
\]
Keep row zero and replace every row \(a>0\) by
\((T_a-y_p(a)T_0)/2\). The resulting matrix is integral. Modulo two,
row zero has entries \(y_q(b)\), including \(y_q(0)=1\).
Every other entry reduces to
\[
 y_p(a)y_q(b)P_{ab}+x_p(a)x_q(b)Q_{ab}.
\]
For \(N>4\) these rows agree with rows \(1,\dots,N\) of the identity
by the parity observations and \(x_p(N)=qn\) even.
At \(N=4\) the only change is the displayed invertible corner,
since \(x_2(1)=x_2(2)=1\). The full binary rank proves the claim
by Lemma~\ref{lem:lift}.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{thm:small}]
For \(N\ge8\), Proposition~\ref{prop:affine} and Lemma~\ref{lem:mean}
give rank at least \((N+1)+(N-1)^2=M_N\). Lemma~\ref{lem:affine}
gives the matching upper bound at all lengths. It remains to ensure that
the higher blocks cannot save rank at \(N=4,6\).
In either case \(Z_d=C_d\) is supported at \((d,d)\) alone.

For \(N=4\), \(\mathcal D_1=Z_1+2Z_2\). Dividing row \(a\) by \(a\) and
column \(b\) by \(b\) on \(H_1\) gives \(C_1+C_2/2\) there.
After division by two and reduction modulo two, only the \((2,2)\)
entry of \(Q\) can have changed. Either value leaves the corner
invertible. Thus \(r_1\ge3\), and \(r_0+r_2\ge5\) by \eqref{eq:loss}.
The rank is at least \(5+3\cdot3=14\) since \(g_2=2\).

For \(N=6\), \(g_2=9,\ g_3=5\) and \(r_3\le1\).
If \(r_2>0\), \eqref{eq:loss} bounds the total possible loss in the
first two blocks by \(6(r_2+r_3)\le9r_2+5r_3\).
Otherwise \(\mathcal D_2=Z_2+\tfrac92 Z_3=0\), so
\(\mathcal D_1=Z_1+Z_2+\tfrac32 Z_3=Z_1-3Z_3\).
Dividing rows and columns as before and multiplying by three
gives \(3C_1-C_3\) on \(H_1\), congruent to \(-2Q\) modulo four.
Hence \(r_1\ge5\), and \(r_0+r_3\ge7\) suffices.
This finishes the two exceptional lengths.
\end{proof}

\section{A symmetry cost at order four}\label{sec:eight}

For \(N=8\) the only fourth difference is on the line \(a=b=4\).
For \(Y\in\cM_{8,4}\) this difference is nonzero and divisible by 16,
so Lemma~\ref{lem:bound} forces the entries there to be \(s(-1)^u\)
for a single sign \(s\). The other lines are unrestricted.
We first find a lift for every such input, then choose the short
lines so that every invariant lift has strictly larger rank.

\subsection{Bounding a binary rank by three permutations}\label{sec:eight-free}

Let \(e=\varnothing\). For any sign matrix \(Y\) normalize its empty
row and column to ones and record negative entries over \(\F_2\) by
\[
 Y'_{X,Z}=Y_{X,e}Y_{e,e}Y_{e,Z}Y_{X,Z},\qquad A=(J-Y')/2\bmod 2.
\]
The division is over \(\Z\). If \(A\) has rank \(d'\), factor it
over \(\F_2\) through a space of dimension \(d'\). Take integer
representatives \(P,Q\) of the two factors. Then \(J-2PQ\) lifts \(Y'\)
with rational rank at most \(1+d'\). Restore the original signs by
row and column multiplications. The factors need not be invariant.

For \(Y\in\cM_{8,4}\) the normalizing signs depend only on weights,
so \(A\) is invariant. Let \(\mathcal L\) be the 70 words of weight
four and \(O\) the remaining nonempty words, numbering 185.
In \(\F_2^{\mathcal L}\) set
\[
 V=\operatorname{span}\{X\mapsto\ind_{\{T\subseteq X\}}:|T|\le3\}.
\]
Every row and every column of \(A\) restricts to a member of \(V\).
Indeed, when the other weight is four, the binary entry is affine
in \(u\) by alternation. Otherwise the line has width at most three.
Interpolate its binary values using integer representatives as in
Lemma~\ref{lem:interpolation}, then reduce modulo two.
Each \(\binom ui\) is a sum of containment indicators for \(i\)-sets
inside the word on the other side.

To bound the rank of \(A\), we will take differences under a small
group of permutations. On the column side we pay for vectors fixed
by the group. On the row side we pay for the span of differences.
We want their \emph{sum} small. The following choice gives a sum of
53 on the middle layer. Number the ground set from 0 through 7 and take
\[
 \tau_0=(0\ 1)(2\ 3),\quad \tau_1=(4\ 5)(6\ 7),\quad
 \tau_2=(2\ 3)(4\ 6)(5\ 7).
\]
Write \(Dv=(v\circ\tau_i-v)_{i=0,1,2}\) and let \(D_O\) be the same
operator on \(O\). On the middle layer define
\[
 V_0=\{v\in V:Dv=0\},\qquad
 V_1=\operatorname{span}\{v\circ\tau_i-v:v\in V,\ i=0,1,2\}.
\]
Applying rank-nullity to \(D\) on the column space of \(A\) gives
\begin{equation}\label{eq:eight-binary}
 \rk A\ \le\ \dim V_0+\dim\ker D_O+\rk(DA)
 \ \le\ 185+\dim V_0+\dim V_1.
\end{equation}
For the first inequality, the empty coordinate vanishes and a vector
in the kernel is determined by its restrictions to \(\mathcal L\)
and \(O\). For the second, the row of \(DA\) indexed by \(i,X\) is
\(Z\mapsto A_{X,\tau_i Z}-A_{X,Z}\), by invariance and
\(\tau_i^2=1\). It vanishes at \(e\) and restricts to \(V_1\)
on \(\mathcal L\). Its restriction to \(O\) lies in the image of
\(D_O^{\mathsf T}\), since the permutation matrices of the involutions
are symmetric. Thus \(\rk(DA)\le\dim V_1+\rk D_O\).

\begin{lemma}\label{lem:eight-dims}
For these three involutions, \(\dim V_0=13\) and \(\dim V_1=40\).
\end{lemma}
\begin{proof}
\emph{Why thirteen evaluations?}
The involutions commute, and the eight products
\(\tau_2^{e_2}\tau_1^{e_1}\tau_0^{e_0}\), \(e_i\in\{0,1\}\),
are distinct, as one sees by applying them to 0 and 4.
They generate an elementary abelian group of order eight.
Encode \(X\) by \(b(X)=\sum_{a\in X}2^a\). For example
\(15=2^0+2^1+2^2+2^3\) labels \(\{0,1,2,3\}\), fixed by all three
permutations. Compute the least label among the eight images of
each four-set. On the 70 points of \(\mathcal L\) this gives the
following 16 orbit representatives, with three marked for elimination.
\begin{equation}\label{eq:orbit-list}
 15,\ 23,\ 29,\ 51,\ 53,\ 54,\ 60,\ 83,\ 85,\ \boxed{92},\
 99,\ 101,\ \boxed{108},\ 113,\ 116,\ \boxed{240}.
\end{equation}

A vector \(v\in V_0\) is constant on each orbit. Write \(w_x\)
for its value at label \(x\). The degree restriction gives three
more equations. In each row below, take all 16 four-sets formed
by choosing one endpoint of each of the four pairs. Their values
sum to zero in \(\F_2\). Indeed, for any generating monomial of
\(V\) some pair is disjoint from its index \(T\), and the two
choices from this pair contribute equally. Replacing each four-set
by its orbit representative and cancelling duplicate terms gives
\begin{equation}\label{eq:orbit-equations}
\begin{array}{c@{\qquad}rcl}
(0,2)(1,4)(3,7)(5,6) & w_{92}  &=& w_{51}+w_{53}+w_{54}+w_{60}+w_{83},\\
(0,2)(1,4)(3,6)(5,7) & w_{108} &=& w_{51}+w_{53}+w_{54}+w_{60}+w_{99},\\
(0,4)(1,5)(2,6)(3,7) & w_{240} &=& w_{15}+w_{51}+w_{60}.
\end{array}
\end{equation}
For example, the first row gives the multiset
\[
 23,29,54,60,83,85,113,116,\quad 23,29,85,92,51,53,113,116.
\]
Thus the unboxed labels determine \(v\).

\emph{Checking the dimensions.}
Let \(E\) be the \(70\times93\) matrix of containment indicators
defining \(V\), with rows \(X\) and columns \(T\).
Set \(E_i(X,T)=E(\tau_i X,T)-E(X,T)\).
Concatenate these matrices horizontally to obtain \(F\).
Its column span is \(V_1\).
The following binary elimination reproduces the dimension checks.

Process columns of \(F\) in increasing order of \((b(T),i)\),
using the largest label in the support as pivot. Start with an
empty list. For each column run through the list in insertion
order, adding a listed vector if its pivot is present. Append
the remainder if nonzero. Addition of a listed vector is reversible,
so the list always spans the columns processed so far.
The 279 columns leave 40 vectors. Clearing the later pivots
from earlier vectors in reverse order gives 40 vectors with an
identity submatrix on the pivot coordinates.

To check the reverse bound for \(V_0\), prescribe a unit vector
on the 13 unboxed labels, compute the three missing entries by
\eqref{eq:orbit-equations} and extend by constancy on orbits.
All 13 resulting vectors reduce to zero against the list obtained
from the columns of \(E\) in increasing order of \(b(T)\). Thus
they belong to \(V\), are fixed, and restrict to the identity on
the prescribed coordinates. Lean verifies both identity tests
and membership of the witnesses by binary addition. It also
checks the upper bound for \(V_0\) independently by reducing
every row of \(E\) against the rows of the three \(E_i\) and
the 13 unboxed rows of \(E\), with pivots ordered by \(255-b(T)\).
\end{proof}

By \eqref{eq:eight-binary}, \(\rk A\le185+13+40=238\). Restoring
the signs after lifting the two factors gives \(\Rf(8,4)\le239\).

\subsection{Forcing rank in the invariant blocks}\label{sec:eight-inv}

The invariant upper bound is an instance of Theorem~\ref{thm:upper}.
Take \(j=4\), so \(t=3\) and the sum in \eqref{eq:upper} vanishes.
The construction modulo sixteen has rank at most
\(3\cdot56+2\cdot37=242\), and also works modulo four.

For the reverse inequality define an integer matrix \(Z\) by the
following blocks indexed by weights. Put identities on layers
\(1,2,5,6,7,8\), put inclusion and its transpose on \((3,4)\)
and \((4,3)\), and put intersection size \(u\) on \((4,4)\).
All other entries are zero. Then \(Y_{X,W}=(-1)^{Z_{X,W}}\)
belongs to \(\cM_{8,4}\) by its alternating middle line.

Let \(A\) now be an invariant integer lift of this \(Y\). Form \(B\)
by retaining its empty row and replacing every other row \(X\) by
\((A_{e,*}-A_{X,*})/2\). This preserves integrality and invariance
and cannot increase rational rank. Since \((-1)^z\equiv1-2z\pmod4\),
we have \(B=Z'+2T\), with \(Z'\) obtained by replacing the empty row
of \(Z\) by ones and \(T\) an invariant integer matrix.

Write \(P_i(a,b),C_i(a,b)\) for the coefficients in \eqref{eq:coeff}
of \(Z',T\), respectively. The constant empty row uses \(i=0\).
The inclusion blocks use \(\binom u3\), and the middle block uses
\(\binom u1\). The identity on layer \(a=1,2\) uses \(\binom ua\).
For \(a=5,6,7,8\) the identity has the following expansions, in order,
on its admissible interval.
\[
 -4+3u-2\binom u2+\binom u3,\qquad
 10-4u+\binom u2,\qquad u-6,\qquad 1.
\]
Use the harmonic blocks \emph{before} rescaling in the proof of
Theorem~\ref{thm:harmonic}. Their entries for \(B\) are
\begin{equation}\label{eq:eight-raw}
 \sum_{i=j}^k (P_i(a,b)+2C_i(a,b))
       \binom{8-i-j}{8-b-j}\binom{a-j}{i-j},
 \qquad k=\min(a,b,8-a,8-b).
\end{equation}

The two inclusion blocks exchange the weights 3 and 4, with
multipliers \(5-j\) and \(4-j\) in degrees \(0\le j\le3\).
One multiplier is even. Table~\ref{tab:eight} rescales rows and
columns so both pivots become odd. The order of the weights keeps
the unknown corrections above the diagonal modulo two, with just one possible
exception.

\begin{table}[ht]
\centering\small
\begin{tabular}{c@{\quad}l@{\quad}l@{\quad}ccc}
\hline
\(j\)&Row order&Column order&Double rows&Halve rows&Halve columns\\
\hline
0 & 3,4,0,1,2,5,6,7,8 & 4,3,0,1,2,5,6,7,8 & 1,5,7 & 4 & 1,3,5,7\\
1 & 3,4,1,2,5,6,7 & 4,3,1,2,5,6,7 & --- & 3 & 4\\
2 & 3,5,2,6,4 & 4,5,2,6,3 & --- & --- & 3\\
3 & 4,5,3 & 3,5,4 & --- & --- & 4\\
\hline
\end{tabular}
\caption{Minors in the first four harmonic degrees. All entries in the
table are weights apart from the degree \(j\). In the first two
degrees we can omit the first row and first column together.}\label{tab:eight}
\end{table}

Here is the full divisibility test for the table.
Let \(l_a,r_b\) be twice the listed row and column multipliers,
so an unchanged weight has value 2. For each row position \(x\)
and column position \(y\) with weights \(a,b\), take
\(d_{xy}=8\) if \(y\le x\) and \(4\) otherwise. Set
\(F_i=l_ar_b\binom{8-i-j}{8-b-j}\binom{a-j}{i-j}\)
for \(j\le i\le k\), and zero elsewhere. Substitution gives
\[
 d_{xy}\mid \sum_{i=0}^4 F_i P_i(a,b)-4\ind_{\{x=y\}},
 \qquad d_{xy}\mid 2F_i\quad(0\le i\le4),
\]
except that the second test may fail at \(i=a=b=4\) in degrees
zero and one. For instance in degree zero, at \(a=4,b=3\),
\(l_a=r_b=1\) and \(F_3=4\). At \(a=b=4\), \(F_4=2\),
so \(2F_4\) is divisible by four but not eight.
These tests involve only the displayed integers. Lean checks every
position of the four blocks and of the two shortened minors by
kernel reduction.

The scaled entries in \eqref{eq:eight-raw} have denominator four
before cancellation. Thus if \(C_4(4,4)=0\), all four scaled
matrices are integral and upper triangular with unit diagonal
modulo two. Their determinants are odd, so their ranks give
\[
 \rk_{\Q}B\ge9+7\cdot7+20\cdot5+28\cdot3=242.
\]
If \(C_4(4,4)\ne0\), discard the first row and column in each of
degrees zero and one. The remaining minors still pass both tests.
This loses at most \(1+7\) in the rank estimate, while degree four,
with entry \(2C_4(4,4)\), contributes 14.
Hence every invariant lift has rank at least 242. Together with the
unrestricted construction this proves Theorem~\ref{thm:eight}.
For this same input, Theorem~\ref{thm:cutoff} permits an invariant
lift modulo four whose degree-four block is zero over \(\Q\).
Its total rank still exceeds \(g_4=14\).

\section{Inclusion on consecutive weight layers}\label{sec:incidence}
For the lower construction take
\[
 \cE=\{X:|X|<m\},\qquad \cB=\{Z:m\le|Z|<2m\},\qquad
 C_{X,Z}=\ind_{\{X\subseteq Z\}}\quad(X\in\cE,\ Z\in\cB).
\]
We will place one copy of \(C\) on rows of weight below \(m\).
Complements and transposition yield three more rectangles. We need
independence of the rows after reduction modulo two. Keeping
all the indicated layers allows the same argument in every characteristic.

For \(2m\le N+1\) the independence also follows from the strong
shattering criterion of Moran and Rashtchian~\cite[Lemma~16(2)]{MR}.
For any set of size below \(m\), fixing \(m\) ones outside that set and
all other outside coordinates to zero realizes all patterns within the
band. Amireddy et al.~\cite[Claim~3.2.3]{A} give a detection argument
for polynomials of degree at most \(m-1\) on consecutive layers.
We include the short alternating-sum proof for the precise rectangular
matrix needed here.

\begin{theorem}\label{thm:incidence}
If \(2m\le N+1\), the rows of \(C\) are linearly independent over every
field. In particular \(C\) has a right inverse over that field.
\end{theorem}
\begin{proof}
Let \(b_A\) be coefficients over the field and put
\(F(X)=\sum_{A\in\cE,\ A\subseteq X} b_A\). A dependence of the rows
gives \(F=0\) on \(\cB\). We first descend in weight to prove \(F=0\)
on \(\cE\).

Take \(|X|<m\), assuming the assertion at larger weights below \(m\).
Choose a set \(P\) of \(m\) elements disjoint from \(X\). This is possible
because \(|X|\le m-1\) and \(2m\le N+1\). Then
\begin{equation}\label{eq:descent}
 \sum_{T\subseteq P}(-1)^{|T|} F(X\cup T)=0.
\end{equation}
For each \(A\) choose \(i\in P\setminus A\). Pair \(T\) not containing \(i\)
with \(T\cup\{i\}\). The two inclusion tests for \(A\) have the same
outcome, and the signs cancel. This proves \eqref{eq:descent} coefficient
by coefficient. Every nonempty \(T\) gives a weight strictly larger than
\(|X|\) and below \(2m\). Thus \(F(X\cup T)=0\) by the hypothesis on \(\cB\)
or by descent. The empty set therefore gives \(F(X)=0\).

Now ascend in weight over \(A\in\cE\). The equation \(F(A)=0\)
contains \(b_A\) with coefficient one, and the other coefficients have
already vanished on proper subsets. Thus the dependence is trivial.
Full row rank gives a surjective linear map and hence a right inverse.
\end{proof}

\subsection{The four rectangles}
Let \(m\ge1\) and \(4m\le N\). Write \(\cE^*,\cB^*\) for the families
of complements of members of \(\cE,\cB\). First put \(Y_{X,Z}=1\)
everywhere. Change the following entries to \(-1\).
\begin{itemize}
\item For \(X\in\cE\) and \(Z\in\cB\), change the entry if \(X\subseteq Z\).
\item Make the same change at the transposed position, at the position
with both sets complemented, and at its transpose.
\end{itemize}
Finally set \(Y_{X,Z}=(-1)^{|X\cap Z|}\) when \(|X|=|Z|=2m\).
These rules use only weights and intersection size. In particular,
\(X\subseteq Z\) is tested by \(u=a\), and \(Z\subseteq X\) by \(u=b\).

\begin{lemma}\label{lem:witness}
This matrix belongs to \(\cM_{N,m}\) and is symmetric under transposition.
\end{lemma}
\begin{proof}
The rule is symmetric in the two words.
Each of the four rectangles touches a weight outside \([m,N-m]\).
Thus every line with \(k\ge m\) is constant one except the line at
\((2m,2m)\). There \(u_0=0\), \(k=2m\), and the signs alternate.
The converse in Theorem~\ref{thm:windows} gives divisibility for
every \(m>0\). Lemma~\ref{lem:bound} gives a nonzero difference on
the alternating line.
\end{proof}

\begin{lemma}\label{lem:blocks}
Choose any \(U\) of weight \(2m\). Select the rows in
\((\cE,\cE^*,\cB,\cB^*,\{U\})\) and the columns in
\((\cB,\cB^*,\cE,\cE^*,\{U\})\), in the indicated order.
On this submatrix the row and column of \(U\) consist of ones,
and the remaining part is \(J-2B\) with
\[
 B=\operatorname{diag}(C,C,C^{\mathsf T},C^{\mathsf T}).
\]
\end{lemma}
\begin{proof}
The four families have disjoint weight ranges and avoid weight \(2m\)
because \(4m\le N\). Ordering each complemented family by its original
members gives the same inclusion tests. The transposed rectangles
give the two transposes. Every other selected entry is one, including
\(Y_{U,U}=(-1)^{2m}\).
\end{proof}

\subsection{Using the alternating layer}

\begin{lemma}\label{lem:middle}
Put \(t=N-2m-2\). One can add \(t\) rows and \(t\) columns of weight
\(2m\) just before \(U\) in Lemma~\ref{lem:blocks}. The row and column
of \(U\) still consist of ones, and \(B\) becomes
\(B'=\operatorname{diag}(B,I_t)\).
\end{lemma}
\begin{proof}
Choose \(V\subseteq U\) with \(|V|=2m-2\) and distinct
\(c,d\in U^c\). This is possible since \(N-2m\ge2\). Use
\(S=U^c\setminus\{c,d\}\), of size \(t\), to index the new rows and columns
\[
 X_i=V\cup\{c,i\},\qquad Z_j=V\cup\{d,j\}\qquad(i,j\in S).
\]
Both words have weight \(2m\), so their entries against the original
four families are one by Lemma~\ref{lem:blocks}. Each meets \(U\) in
\(V\), of even size. Finally,
\[
 |X_i\cap Z_j|=2m-2+\ind_{\{i=j\}},\qquad
 Y_{X_i,Z_j}=1-2\ind_{\{i=j\}}.
\]
This gives the claimed identity block, including the case \(t=0\).
\end{proof}

Figure~\ref{fig:blocks} shows \((J-Y)/2\) with the new block. The row
of \(U\) is zero here. In Lemma~\ref{lem:anchor} the last row of the
approximant is kept unchanged, so the bottom right entry of
\(\overline{M'}\) is one.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.27cm,y=-.62cm,every node/.style={font=\small}]
\foreach \x/\w/\y/\h/\lab in {0/2/0/1/C,2/2/1/1/C,4/1/2/2/C^{\mathsf T},5/1/4/2/C^{\mathsf T},6/1/6/1/I_t}{
 \fill[black!12] (\x,\y) rectangle ++(\w,\h);
 \node at (\x+.5*\w,\y+.5*\h) {\(\lab\)};
}
\draw[thick] (0,0) rectangle (7.65,7.65);
\foreach \x in {2,4,5,6}{\draw[thin,black!50] (\x,0)--(\x,7.65);}
\foreach \y in {1,2,4,6}{\draw[thin,black!50] (0,\y)--(7.65,\y);}
\draw[thick] (7,0)--(7,7.65) (0,7)--(7.65,7);
\foreach \x/\lab in {1/\cB,3/\cB^*,4.5/\cE,5.5/\cE^*,6.5/Z_j,7.325/U}{
 \node at (\x,-.45) {\(\lab\)};
 \node at (\x,7.325) {\(0\)};
}
\foreach \y/\lab in {.5/\cE,1.5/\cE^*,3/\cB,5/\cB^*,6.5/X_i,7.325/U}{
 \node[anchor=east] at (-.1,\y) {\(\lab\)};
}
\foreach \y in {.5,1.5,3,5,6.5}{\node at (7.325,\y) {\(0\)};}
\end{tikzpicture}
\caption{Selected part of \((J-Y)/2\), drawn schematically. Different row
and column orders place all four incidence rectangles on the diagonal.
A star denotes complements. Blank rectangles are zero. The rows \(X_i\)
and columns \(Z_j\) give \(I_t\). The last row and column use the same word
\(U\).}\label{fig:blocks}
\end{figure}

\begin{lemma}\label{lem:compress}
For the rectangle \(B\) of Lemma~\ref{lem:blocks}, there exist binary
matrices \(L,R\) with \(L\overline B R=I_{4S_m}\). For \(B'\) in
Lemma~\ref{lem:middle} the corresponding identity has size \(4S_m+t\).
\end{lemma}
\begin{proof}
By Theorem~\ref{thm:incidence} choose \(P\) with \(\overline C P=I_{S_m}\).
Put \(V=\operatorname{diag}(\overline C,\overline C)\) and
\(Q=\operatorname{diag}(P,P)\). We have \(VQ=I_{2S_m}\). Take
\(L=\operatorname{diag}(I_{2S_m},Q^{\mathsf T})\) and
\(R=\operatorname{diag}(Q,I_{2S_m})\). The two resulting diagonal blocks
are \(VQ\) and its transpose. Append \(I_t\) as a diagonal block to both
\(L\) and \(R\) to handle \(B'\).
\end{proof}

\begin{theorem}\label{thm:lower}
For \(m\ge1\) and \(4m\le N\) there is a matrix \(Y\in\cM_{N,m}\)
such that any integer matrix \(A\equiv Y\pmod4\) has
\(\rk_{\Q} A\ge4S_m+N-2m-1\).
\end{theorem}
\begin{proof}
Use the matrix of Lemma~\ref{lem:witness}. Restrict \(A\) to the rows
and columns of Lemma~\ref{lem:middle}. Lemmas~\ref{lem:compress}
and~\ref{lem:anchor} give this submatrix rank at least
\(4S_m+t+1=4S_m+N-2m-1\). Restriction cannot increase rank.
\end{proof}

\begin{proof}[Proof of \eqref{eq:budget}]
Use the direct count following Theorem~\ref{thm:upper} at \(j=2\),
where \(S_2=N+1\), and apply either bound to the witness of
Theorem~\ref{thm:lower}.
\end{proof}

\begin{theorem}\label{thm:ends}
For \(1\le m\le N/2\) there is a \(Y\in\cM_{N,m}\) such that
every integer matrix \(A\equiv Y\pmod4\) has \(\rk_{\Q}A\ge2S_m+1\).
If \(N<4m\), then \(g_m\le2S_m\) and \(\delta<0\).
\end{theorem}
\begin{proof}
Start with ones. For words of weight outside \([m,N-m]\) set their
diagonal entries to \(-1\). These positions lie on lines without a
window, and equality of the two words is detected by \(a=b=u\).
At \(a=b=m\) put \(Y_{X,Z}=(-1)^{m+u}\). This line alternates, giving
membership as before. The words of weight below \(m\) and their complements give
\(2S_m\) indices, with a border supplied by any word of weight \(m\).
Its own diagonal entry is \((-1)^{2m}=1\).

If \(N<4m\), then \(mB_m=(N-m+1)B_{m-1}\le3mB_{m-1}\), whence
\(g_m\le2B_{m-1}\le2S_m\). Also
\[
 N^2+3N\le4mN+2N<8m(N-m)+8m
\]
since \(N+1\le4m\) and \(N\le2(N-m)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Use the construction of Theorem~\ref{thm:lower}, now with
\(W=\{2m+1,\ldots,N-2m\}\). No row or column used in
Figure~\ref{fig:blocks} has weight in \(W\). Set the entries on each
equal-weight block in \(W\) to \((-1)^{a-1+u}\), and all other entries
meeting those weights to one. The new lines are alternating or constant.
The alternating line at \((2m,2m)\) is unchanged, so the matrix still
belongs to \(\cM_{N,m}\). Lemma~\ref{lem:extend} adds
\(\sum_{a\in W} d_a=E_{N,m}\) to the lower bound, by subtracting
the sum formula of Section~\ref{sec:layers} at \(2m\) from that at \(N-2m\).
This part uses no primality assumption. The upper bound comes from
Theorem~\ref{thm:upper} at \(j=2\). Subtracting the endpoints gives
the stated width.
\end{proof}

\section{The exceptional window at order three}\label{sec:cubic}

\subsection{Why only four weights matter}
For four signs the condition
\(8\mid y_0-3y_1+3y_2-y_3\) is equivalent to
\[
 (y_0=y_2,\ y_1=y_3)\qquad\text{or}\qquad
 (y_0=y_3,\ y_1=y_2).
\]
Indeed zero forces \(y_0-y_3=3(y_1-y_2)=0\), and either extremum
forces alternation. The converse follows by substitution.
If two adjacent windows are admissible, a nonconstant palindrome
in either position is impossible. Its three signs in the overlap
have different endpoints and are neither all equal nor alternating.
The other window could only be a palindrome, but that would require
the unequal adjacent pair of the overlap to be equal.
Thus a line with \(k\ge4\) has period two.

Use the affine lift on every line of period two. On the remaining
lines interpolate exactly through the first three entries, or through
all entries if there are fewer. A nonperiodic line of width three has
third difference zero, so its quadratic interpolant also matches the
fourth entry. This gives \eqref{eq:coeff} with \(C_i=0\) for \(i>2\)
and \(C_2=0\) on \(H_4\times H_4\).
The only weights of \(H_2\) outside \(H_4\) are \(2,3,N-3,N-2\)
when \(N\ge8\). Hence \(r_2\le8\), by splitting off these rows and
columns as in Theorem~\ref{thm:upper}. The rank is at most
\[
 (N+1)+(N-1)^2+8g_2=M_N+8g_2=5N^2-13N+2=C_N .
\]

\subsection{Two binary rectangles}
The factor eight suggests using each of the four weights once
as a row weight and once as a column weight. For \(N\ge15\)
the partner weights \(6,7,N-6,N-7\) are distinct and disjoint from
these four. Table~\ref{tab:cubic} gives the two basic rectangles.
In both rows, compute \(\binom u2\) in the integers before reducing modulo two.

\begin{table}[htbp]\centering
\begin{tabular}{ccccc}
\hline
weights & signs in order of \(u\) & \((1-Y)/2\bmod 2\)
  & binary rank, odd \(N\) & even \(N\)\\
\hline
\(2,6\) & \(+,+,-\) & \(\binom u2\) & \(\ge B_2\) & \(\ge B_2\)\\[2pt]
\(3,7\) & \(-,+,+,-\) & \(1+u+\binom u2\) & \(\ge B_2\) & \(\ge B_2-N\)\\
\hline
\end{tabular}
\caption{Two sign patterns and the binary ranks used in the lower
bound. Each contributes four copies, from transposition and simultaneous
complementation. The second pattern uses the exceptional palindrome.}
\label{tab:cubic}
\end{table}

\begin{lemma}\label{lem:cubicrank}
The binary formulas in Table~\ref{tab:cubic} give the stated rank
bounds for \(N\ge8\) in the first row and \(N\ge9\) in the second.
\end{lemma}
\begin{proof}
Work over \(\F_2\). Label vertices by \(p_i\) and unordered pairs by
\(q_{ij}=q_{ji}\), putting \(q_{ii}=0\). Suppose
\[
 F(X)=\sum_{i\in X}p_i+\sum_{\{i,j\}\subseteq X} q_{ij}
\]
is constant on the \(h\)-sets, \(2\le h\le N-2\), where the second
sum is over pairs of distinct vertices. Fix \(i\ne j\) and adjoin
\(i\) or \(j\) to a common \((h-1)\)-set disjoint from them.
Subtracting the evaluations and exchanging \(t\) and \(u\) in
the common set shows
\begin{equation}\label{eq:swap}
 q_{it}-q_{jt}=w_{ij}\quad(t\ne i,j),\qquad
 p_i-p_j+(h-1)w_{ij}=0 .
\end{equation}
Indeed, the other \(h-2\) vertices can avoid \(i,j,t,u\).

For the first rectangle take a row dependence \(q\).
It says \(F=0\) with \(h=6,\ p=0\). Then \(w_{ij}=0\) for every pair,
so all pair labels are equal. As \(\binom62=15\) is odd, they vanish.
This proves the first bound. It is also the case \(t=2,k=6,p=2\)
of Wilson's rank formula for inclusion matrices~\cite[Theorem~1]{W},
since \(\binom62,\binom51,\binom40\) are all odd.

For the second rectangle let \(A_h\) be the evaluation matrix of \(F\)
on \(h\)-sets, with \(N+B_2\) columns. Let \(G\) be \(A_3\) with
the vertex columns complemented. The second binary rectangle equals
\(G A_7^{\mathsf T}\), since the number of vertices in a 7-set outside
a given 3-set is \(7-u\) and there are \(\binom u2\) common pairs.

We prove \(\rk A_7\ge B_2\) for both parities and \(\rk G\ge B_2\) for even \(N\).
In either kernel \(F\) is constant on the relevant layer, with value
zero for \(A_7\) and \(\sum_i p_i\) for \(G\). Since \(h\) is odd,
all \(p_i=P\) by \eqref{eq:swap}.
A kernel vector is determined by the \(N-1\) pair labels incident with
a fixed vertex \(r\) and one more label avoiding \(r\). To see this,
suppose these \(N\) labels vanish. Taking \(t=r\) gives \(w_{ij}=0\)
for \(i,j\ne r\), so every label avoiding \(r\) equals the extra one.
Thus \(q=0\), and \(P=0\) follows from \(7P=0\) or \(3P=NP=0\),
respectively. Rank-nullity gives the two estimates. For even \(N\),
the product therefore has rank at least \(2B_2-(N+B_2)=B_2-N\).

For odd \(N\), append to \(G\) the \(N\) rows testing the sums
\(\sum_j q_{ij}\) and one row testing the sum of all labels.
These rows annihilate \(A_7^{\mathsf T}\), since each vertex of a 7-set
lies in six of its pairs and \(7+\binom72=28\).
The augmented matrix has trivial kernel. In fact, summing
\eqref{eq:swap} over \(t\ne i,j\) gives \((N-2)w_{ij}=0\) by the
vertex tests, so all pair labels equal some \(Q\).
Now \(3P+3Q=NP\) implies \(Q=0\), and the last test gives \(P=0\).
Thus adjoining these rows leaves the product rank unchanged while
making the left factor injective. This proves the bound \(B_2\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
For \(N\ge15\) start with ones, insert the two rectangles in
Table~\ref{tab:cubic}, and also insert their simultaneous complements
and all four transposes. Complementation preserves the pattern in
the shifted variable \(u-u_0\), since the new intersection size is
\(N-a-b+u\) on the original low weights. This defines invariant entries.
On the remaining positive weights, including \(N\), use the diagonal
blocks from Lemma~\ref{thm:staircase}. In particular \((4,4)\)
supplies an alternating line. The \(2,6\) rectangle has no window and
the \(3,7\) rectangle has zero difference. The resulting matrix belongs
to \(\cM_{N,3}\).

In \((J-Y)/2\) the eight rectangles form a direct sum after reordering.
Each binary matrix of rank \(b\) can be compressed to \(I_b\) by
left and right multiplication, by choosing a basis of the image,
preimages of its vectors and a left inverse on the image.
The full word adds a scalar one, and the empty word supplies the border.
The remaining \(N-9\) proper positive layers each contribute \(N\) in
Lemma~\ref{lem:extend}, less one when both the layer and \(N\) are even.
For even \(N\) the eight omitted weights include exactly four even ones,
\(2,6,N-2,N-6\). Thus only \(N/2-5\) of the remaining layers lose one.
The rectangle rank bounds, these layers and the two border terms give each lift the lower bound
\[
 8B_2+(N-9)N+2-\ind_{\{N\text{ even}\}}(4N+N/2-5)
 = C_N-\ind_{\{N\text{ even}\}}(4N+N/2-5).
\]

To check the crossing, \(6(g_3-C_N)\) at \(N=34+x\) equals
\(x^3+66x^2+1103x+498\), positive for \(x\ge0\).
For \(15\le N\le33\) direct substitution gives
\(C_N-\ind_{\{N\text{ even}\}}(4N+N/2-5)>g_3\).
For \(12\le N\le14\), \(4S_3>g_3\) suffices by Theorem~\ref{thm:lower}.
For \(6\le N\le11\) use \(M_N-\varepsilon_N>g_3\) from
Theorem~\ref{thm:small}. These finite comparisons are checked by
integer reduction in Lean.
\end{proof}

\section{Resolving the comparison}\label{sec:transition}

Write \(p=N-m+1\) and \(r=N-2m+1\) in this section.
We first estimate the cost of the extreme weights.
For background on binomial tail-to-mass ratios, see
Zhu, Li and Hayashi~\cite[Section~2.1, Theorem~2.1]{ZLH}.

\begin{lemma}\label{lem:volume-estimate}
For \(4m\le N\) one has
\begin{equation}\label{eq:sandwich}
 (N-2m+2) S_m\le m B_m\le (N-2m+3)S_m .
\end{equation}
If also \(m\ge1\), then
\begin{equation}\label{eq:gap}
 (N-m+1)g_m=(N-2m+1)B_m.
\end{equation}
\end{lemma}
\begin{proof}
Both inequalities are equalities at \(m=0\). Suppose \eqref{eq:sandwich} holds at \(m\)
and \(4(m+1)\le N\). The left inequality gives \(2S_m\le B_m\) for
\(m>0\) since \(N-2m+2\ge2m\). The same bound holds at \(m=0\).
Substitute \(S_{m+1}=S_m+B_m\) and
\((m+1)B_{m+1}=(N-m)B_m\) into the two desired inequalities at \(m+1\).
The first becomes \((N-2m)S_m\le mB_m\). The second becomes
\((m-1)B_m\le(N-2m+1)S_m\), which follows by subtracting \(B_m\ge2S_m\)
from the upper estimate for \(mB_m\). This proves \eqref{eq:sandwich}.
For \eqref{eq:gap} use \(mB_m=(N-m+1)B_{m-1}\).
\end{proof}

\begin{lemma}\label{lem:binomial}
If \(N\ge40\) and \(4\le m\le N/4\), then \(B_m>(N+1)^3\).
\end{lemma}
\begin{proof}
The binomial coefficients do not decrease from index \(4\) through \(m\).
Writing \(N=40+t\), expand
\(N(N-1)(N-2)(N-3)-24(N+1)^3\).
Using \(t^i\ge0\) for \(1\le i\le4\) in this expansion gives a positive
lower bound, proving the claim at index \(4\).
\end{proof}

\subsection{Controlling the remainder}

\begin{lemma}\label{lem:remainder}
For \(4m\le N\) define \(e_m=mB_m-(r+1)S_m\). Then \(0\le e_m\le S_m\)
and
\begin{equation}\label{eq:error}
 \begin{aligned}
 re_m+2S_m &\le2mS_m &&\text{for }4m\le N,\\
 2mS_m &\le re_m+5S_m &&\text{for }6m\le N.
 \end{aligned}
\end{equation}
\end{lemma}
\begin{proof}
The first bounds are \eqref{eq:sandwich}. Prove \eqref{eq:error}
by induction on \(m\) at fixed \(N\). Both sides vanish at \(m=0\).
At the step to \(m+1\), write \(S=S_m\) and \(e=e_m\). The factor \(r\)
decreases by two. From \(S_{m+1}=S+B_m\) and
\((m+1)B_{m+1}=(N-m)B_m\) we obtain
\[
 e_{m+1}=e+2S.
\]
For the first inequality at \(m+1\), substitute these formulas and
\(mB_m=(r+1)S+e\). The result is
\((r-4)e\le (2m+6)S\), which follows from the first inequality at \(m\).

For the second inequality assume \(6(m+1)\le N\).
The same substitution reduces it to
\((2m+3)S+4e\le re+3B_m\).
By induction \(2mS\le re+5S\), so it suffices that
\(8S+4e\le3B_m\). Indeed \(e\le S\) and \(4S\le B_m\), the latter
by \eqref{eq:sandwich} for \(m>0\) and by \(S_0=0\) otherwise.
\end{proof}

\begin{lemma}\label{lem:identity}
For \(1\le m\le N/4\),
\begin{equation}\label{eq:identity}
 mp(g_m-4S_m)=(\delta+2)S_m+re_m-2mS_m.
\end{equation}
In particular, if \(\delta\le0\) then \(g_m\le4S_m\).
\end{lemma}
\begin{proof}
By \eqref{eq:gap}, \(mpg_m=rmB_m=r(r+1)S_m+re_m\).
Expand \(r(r+1)+2m-4mp=\delta+2\) and use the first inequality
in \eqref{eq:error}.
\end{proof}

The first estimate in \eqref{eq:error} thus settles \(\delta\le0\).
The second will leave a factor \(\delta-3\), so we first rule out
\(1,2,3\) and check the stronger length requirement.

\begin{lemma}\label{lem:residues}
If \(m\le N\) and \(\delta>0\), then \(\delta\ge4\).
If also \(4\le m\le N/4\), then \(6m\le N\).
\end{lemma}
\begin{proof}
The integer \(\delta\) is even. Suppose \(\delta=2\). With
\(x=2N-8m+3\) and \(y=4m-1\), expansion gives
\[
 x^2-2y^2=15.
\]
Reducing modulo three forces both \(x\) and \(y\) to be divisible
by three. Then nine divides the left side but cannot divide \(15\).
This excludes the last positive possibility below four.

For the second assertion put \(N=4m+k\). If \(0\le k<2m\), substituting
in \eqref{eq:delta} and using \(k^2\le4m^2\) and \(4m\le m^2\)
contradicts \(\delta>0\).
\end{proof}

\subsection{Covering the cost of the interior}

\begin{lemma}\label{lem:quartic}
If \(N\ge40\) and \(6\le m\le N/4\), then \(B_m>(N+1)^4\).
\end{lemma}
\begin{proof}
It suffices to check \(m=6\) by monotonicity up to \(m\).
Write \(N=40+k\). Expanding
\(N(N-1)\cdots(N-5)-720(N+1)^4\)
and using \(k^i\ge0\) for \(1\le i\le6\) gives strict positivity.
\end{proof}

\begin{theorem}\label{thm:cost}
If \(4\le m\le N/4\) and \(\delta>0\), then
\(4S_m+r(N+1)<g_m\).
\end{theorem}
\begin{proof}
Lemma~\ref{lem:residues} gives \(6m\le N\). For \(N<40\) this leaves
\(4\le m\le6\). We check the assertion directly for each such \(m\)
and each \(N\) from \(6m\) through \(39\), discarding a pair only if
\(\delta\le0\). The check evaluates \(S_m\) and \(g_m\) from their
definitions by kernel reduction.

Now suppose \(N\ge40\). The second inequality of \eqref{eq:error}
and \eqref{eq:identity} give
\[
 mp(g_m-4S_m)\ge(\delta-3)S_m.
\]
We want \(aS_m\) to fit within this lower bound and exceed
\(mp\,r(N+1)\). We choose a positive integer \(a\) with
\[
 a+3\le\delta,\qquad p^2r(N+1)<a B_m.
\]
If \(m\ge6\), take \(a=1\). This works by Lemmas~\ref{lem:residues}
and~\ref{lem:quartic}, since \(p^2r\le(N+1)^3\).
If \(m=4\) or \(5\), then \(8m\le N\) and \(8m(N-m+1)\le N^2\).
Here \(\delta\ge3N\), so \(a=N+1\) meets the first requirement.
Lemma~\ref{lem:binomial} gives the second.
In both cases \(mB_m=pB_{m-1}\le pS_m\), so
\[
 mp^2r(N+1)<amB_m\le apS_m .
\]
Cancel \(p\) to obtain \(mp\,r(N+1)<aS_m\le mp(g_m-4S_m)\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:exact}]
Primality of \(m+1\) excludes \(m=3\).
For \(m=1,2\), Lemma~\ref{thm:staircase} gives the obstruction.
For \(2m\le N<4m\), Theorem~\ref{thm:ends} gives both \(\delta<0\)
and the obstruction.

It remains to take \(m\ge4\) and \(4m\le N\). If \(\delta>0\),
Theorem~\ref{thm:cost} puts the upper bound in \eqref{eq:budget}
below \(g_m\). If \(\delta\le0\), Lemma~\ref{lem:identity} gives
\(g_m\le4S_m\). Theorem~\ref{thm:lower} forces rank at least
\(4S_m+N-2m-1>g_m\) even for unrestricted approximants.
This proves both equivalences.
\end{proof}

\begin{remark}\label{rem:scope}
The obstruction when \(m\le2\) or \(\delta\le0\) uses only
\(1\le m\le N/2\), without a prime condition.
In the approximation case of Theorem~\ref{thm:exact}, Theorem~\ref{thm:upper}
at \(j=2\) also covers matrices for which all differences vanish.
\end{remark}

\begin{example}\label{ex:short}
At \((N,m)=(26,4)\) we have \(\delta=18\), and
Theorem~\ref{thm:main} gives \(R\le12\,144<12\,350=g_4\).
\end{example}

\section{Comparison with the critical ratio}\label{sec:ratio}
Put \(T=8m(N-m)\). For \(4m\le N\), the cutoff \(N^2+3N-8m\) for
\(T\) lies between \(N^2\) and \(N^2+4N\). For \(2m\le N<4m\)
and \(m\ge2\), \(T\) already meets the upper threshold.
These two sufficient tests lead to a comparison in terms of \(m/N\).

\begin{theorem}[Two sufficient conditions]\label{thm:transition}
Let \(1\le m\le N/2\).
\begin{enumerate}
\item If \(T\le N^2\), \(m\ge4\) and \(m+1\) is prime,
every invariant sign matrix satisfying the divisibility condition in
Definition~\ref{def:class} has an invariant integer approximant modulo
four of rational rank below \(g_m\).
\item If \(T\ge N^2+4N\), some \(Y\in\cM_{N,m}\) forces
rational rank above \(g_m\) for all integer approximants modulo four.
\end{enumerate}
For fixed \(N\) there is at most one integer \(1\le m\le N/2\) with
\(N^2<T<N^2+4N\).
\end{theorem}
\begin{proof}
For \(4m\le N\) we have
\[
 \delta=N^2-T+(3N-8m),\qquad N\le3N-8m<4N .
\]
Thus the first test gives \(\delta>0\) and the second \(\delta<0\).
Use Theorem~\ref{thm:exact} and Remark~\ref{rem:scope}.
For \(N<4m\), Theorem~\ref{thm:ends} gives the obstruction directly.
In fact, for \(2m\le N\le4m\) and \(m\ge2\) we have \(T\ge N^2+4N\).
Indeed, write \(N=2m+k\) with \(0\le k\le2m\). Then
\[
 T-N^2-4N=4m^2+4mk-k^2-8m-4k\ge0
\]
by \(k^2\le2mk\) and \(m\ge2\).

If \(N<4\) there is at most one positive order with \(2m\le N\).
For \(N\ge4\) an order in the open interval must satisfy \(4m\le N\),
by the preceding estimate for \(m\ge2\) and directly for \(m=1\).
For any integers \(0\le u<v\le N/4\) we have
\[
 8v(N-v)-8u(N-u)=8(v-u)(N-u-v)\ge4N .
\]
This proves uniqueness throughout \(1\le m\le N/2\).
\end{proof}

Figure~\ref{fig:decision} summarizes Theorem~\ref{thm:exact} on the
\(\delta\)-axis. The next two examples lie between the thresholds for \(T\).

\begin{example}\label{ex:window}
Both \((N,m)=(40,6)\) and \((189,28)\) satisfy
\(N^2<8m(N-m)<N^2+4N\) and the hypotheses of
Theorem~\ref{thm:exact}. For the first pair \(\delta=40\) and \(R<g_m\).
For the second \(\delta=0\) and \(R>g_m\).
\end{example}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.15cm,y=.92cm,every node/.style={font=\small}]
 \draw[thick,<-] (-5,0)--(-1.65,0);
 \draw[thick,->] (1.65,0)--(5,0) node[right]{\(\delta\)};
 \draw[densely dashed] (-1.65,0)--(1.65,0);
 \foreach \x/\d in {-1.65/0,1.65/4}{
  \fill (\x,0) circle (2.4pt);
  \node at (\x,-.38) {\(\d\)};
 }
 \foreach \x/\d in {-0.825/1,0/2,0.825/3}{
  \draw[thick] (\x-.07,-.09)--(\x+.07,.09) (\x-.07,.09)--(\x+.07,-.09);
  \node at (\x,-.38) {\(\d\)};
 }
 \node[anchor=east] at (-5.12,0) {\(m\ge4\)};
 \node[anchor=east] at (-5.12,-1.07) {\(m=1,2\)};
 \node at (0,-1.07) {\(R(N,m)>g_m\) for every \(N\ge2m\)};
 \node at (-3.35,.45) {\(R(N,m)>g_m\)};
 \node at (0,.45) {Excluded};
 \node at (3.35,.45) {\(R(N,m)<g_m\)};
\end{tikzpicture}
\caption{Theorem~\ref{thm:exact} for prime \(m+1\) and \(N\ge2m\).
For \(m\ge4\), zero lies on the obstruction side and four on
the approximation side. Lemma~\ref{lem:residues} excludes the three
intervening integers. At orders one and two the obstruction holds
regardless of the sign of \(\delta\).}
\label{fig:decision}
\end{figure}

For a description in terms of a ratio, put \(\ac=(1-1/\sqrt2)/2\).

\begin{lemma}\label{lem:root}
For \(2m\le N\), the inequalities \(m\le\ac N\) and \(m\ge\ac N\)
are equivalent, respectively, to \(8m(N-m)\le N^2\) and
\(8m(N-m)\ge N^2\).
\end{lemma}
\begin{proof}
Write \(\ac=(2-\sqrt2)/4\). Compare the nonnegative quantities
\(2N-4m\) and \(\sqrt2 N\) by squaring and expanding.
\end{proof}

\begin{corollary}\label{thm:critical}
Suppose \(4\le m\le N/2\) and \(m+1\) is prime.
If \(m\le\ac N\), then \(R(N,m)<g_m\).
If \(m\ge\ac N+1\), then \(R(N,m)>g_m\), and some \(Y\in\cM_{N,m}\)
forces rank above \(g_m\) even without invariance of the approximant.
\end{corollary}
\begin{proof}
The first assertion follows from Lemma~\ref{lem:root} and part 1
of Theorem~\ref{thm:transition}. For the second, if \(N\le4m\)
then \(T\ge N^2+4N\) as shown in that proof. Otherwise apply
Lemma~\ref{lem:root} at \(m-1\), using \(m-1\ge\ac N\).
In this range, the increase from \(m-1\) to \(m\) is at least \(4N\).
In either case part 2 applies. For the comparison
of \(R(N,m)\) with \(g_m\), the first case supplies a uniform budget
\(g_m-1\) and the second tests the least budget on the stated witness.
\end{proof}

\begin{example}\label{ex:75}
For illustration take \(N=75\). At \(m=10\) the first test gives
\(5200\le5625\), and \(m+1=11\) is prime. At \(m=12\) the second test
gives \(6048\ge5925\). At order \(10\) every admissible matrix has an invariant
approximant below its layer gap. At order \(12\) one matrix forces
rank above the gap.
\end{example}

\section{Formalization and scope}\label{sec:lean}
We use Lean 4.35.0 with Mathlib at commit \code{56a005855ea1}.
The declarations below are in the namespace \code{SignMatrixThresholds}.

\paragraph{From matrices to tables.}
By \code{invariant\_iff\_table}, an invariant sign matrix has a sign
table. By \code{table\_unique}, any two tables representing it agree on
every admissible triple. Every summand of \eqref{eq:diff} uses such a
triple, so both tables have the same common divisors
(\code{common\_congr}). A sign table represents a member of
\(\cM_{N,m}\) exactly when the following holds for every \(d\in\Z\).
\[
  d\mid D\ \text{for all window differences }D\quad
  \Longleftrightarrow\quad d\mid 2^m .
\]
Lemma~\ref{lem:gcd} gives one direction. Conversely, set \(d=2^m\)
to get divisibility. Then set \(d=0\). Since \(0\nmid 2^m\), the
differences cannot all vanish. This proves \code{maximal\_iff\_common}
and identifies the uniform budgets for matrices and tables
(\code{matrix\_budget\_iff} and \code{free\_iff}).

\paragraph{Removing high degrees.}
In \code{HarmonicCutoff.lean}, \code{common\_iff\_coeff} proves
\eqref{eq:coeff-cutoff} for every integral representation of any
congruent matrix. The declaration \code{spectral\_tail\_iff}
relates vanishing of the coefficient tail to that of the blocks.
Together they yield \code{harmonic\_cutoff} for arbitrary integer
tables and \code{maximal\_iff\_cutoff} for signs.
At \((8,4)\), \code{cutoff\_counterexample} pairs the cutoff
modulo four with the lower bound on the total rank.

\paragraph{The two minima.}
Here are the definitions of matching and rank, followed by the statement
of the order-two result. The type \code{Mat N} consists of integer
matrices indexed by pairs of words, and \code{loss N} denotes
\(\varepsilon_N\). The predicates \code{MatrixBudget} and
\code{FreeBudget} quantify over all invariant sign matrices satisfying
the common-divisor characterization above. Their conclusions are
\(\exists A\) with \code{Matches 2 A Y} and \code{qrank A} at most
the given bound, requiring \code{Invariant A} only for the former.
\begin{quote}\small\ttfamily
def Matches (j : \(\mathbb{N}\)) (A Y : Mat N) : Prop :=\\
\quad \(\forall\) X Z, (2 : \(\mathbb{Z}\))\string^j \(\mid\) Y X Z - A X Z\\[3pt]
noncomputable def qrank (A : Mat N) :=\\
\quad (A.map (Int.cast : \(\mathbb{Z}\ \to\ \mathbb{Q}\))).rank\\[3pt]
theorem order\_two\_cost (hN : 4 \(\le\) N) :\\
\quad \(\exists\) r s, IsLeast \{r | MatrixBudget N 2 r\} r \(\land\)\\
\qquad IsLeast \{s | FreeBudget N 2 s\} s \(\land\)\\
\qquad r = (N-1)*N+2 \(\land\) s = (N-1)*N+2-loss N \(\land\) r = s + loss N
\end{quote}
The key steps are \code{spectral\_formula}, \code{affine\_lift\_reduction},
\code{invariant\_forced} and \code{second\_free\_upper}.

For order four, see the namespace \code{Eight}. The two dimension
estimates \code{fixed\_bound} and \code{diffs\_bound} enter the
proof of \code{free\_upper} through \code{binary\_bound}.
The declarations \code{flip\_group}, \code{orbit\_data} and
\code{orbit\_relations} explain the choice of coordinates.
The matching lower bounds are in \code{fixed\_dim} and \code{diffs\_dim}.
The six minors in \code{EightMinors.lean} yield
\code{invariant\_exact}. The result \code{order\_four\_cost}
compares the two least uniform bounds directly.

At order three the main declarations are \code{cubic\_lift}, \code{Binary.cubic\_lower},
\code{cubic\_bounds}, \code{cubic\_exact\_odd} and \code{cubic\_crossing}.

\paragraph{The comparison.}
The declaration \code{maximal\_exists\_iff} identifies the nonempty
range. Within it, \code{staircase\_lower} handles the two small orders
and \code{edge\_lower} handles \(N<4m\). For odd prime windows with
\(4m\le N\), \code{threshold\_bounds} gives \eqref{eq:budget} for \(\Ri\).
The witness of Theorem~\ref{thm:lower} and the same upper bound give
it for \(\Rf\). The partial sum is controlled by \code{volume\_remainder}. The residue checks in
\code{quadratic\_separation} and the finite cases in
\code{edge\_cost\_small} use kernel reduction.
The full comparison is given by \code{all\_orders\_crossing}
and \code{free\_crossing}, with the stronger
one-sided conclusions in \code{obstruction\_all} and
\code{approximation\_all}.

For Corollary~\ref{thm:critical}, \code{ratio\_transition} gives the
matrix statements and \code{ratio\_crossing} gives the comparison
for the least invariant budget. For \(4m\le N\) the library retains independent
proofs in \code{below\_transition} and \code{above\_transition}.
The former and \code{rank\_crossing} assume \(N\ge40\).
The declaration \code{test\_expansions} records two related polynomial identities.

\paragraph{Checks and scope.}
The general bounds are \code{precision\_bound} and
\code{budgets\_together}. The command \code{\#print axioms}
for \code{harmonic\_cutoff}, \code{order\_two\_cost},
\code{order\_four\_cost}, \code{cubic\_crossing} and \code{all\_orders\_crossing} reports
only \code{propext}, \code{Classical.choice} and \code{Quot.sound}.
The file \code{checks/Verify.lean} lists the checks.

Project repository\enspace
\href{https://github.com/ixixi/sign-matrix-thresholds}{\code{github.com/ixixi/sign-matrix-thresholds}}.

The crossing test is exact for every prime window length and also
for length four. We give no general crossing rule for other composite
window lengths.

\paragraph{How far does the cost extend?}\label{q:cost}
A positive cost is equivalent to the existence of a uniform rank
budget sufficient for unrestricted lifts but insufficient for
invariant lifts. Indeed, when the two minima differ, the smaller
minimum itself is such a budget. In Lean, \code{positive\_cost\_iff}
gives the equivalence. Theorem~\ref{thm:eight} answers the existence
question for even \(N\) and \(3\le m\le N/2\) in the affirmative
(\code{higher\_even\_cost} proves \code{HigherEvenCost}).

For even \(N\), Theorems~\ref{thm:cubic} and~\ref{thm:main} give
\[
 0\le 2\bigl(\Ri(N,m)-\Rf(N,m)\bigr)\le
 \begin{cases}
  9N-10 & m=3,\ N\ge16,\\
  5N-2 & m\ge4,\ 4m\le N,\ m+1\text{ prime}.
 \end{cases}
\]
These bounds are \code{even\_cost\_bound}. Neither range contains
the example \((8,4)\), and the estimates alone allow equality
of the two minima. At order three the cost vanishes for odd \(N\ge15\).
This leaves a more specific question.

\paragraph{Open Question.}
Is there an even \(N\ge6\) with \(\Ri(N,3)>\Rf(N,3)\)?
The proposition \code{EvenCubicCost} records this question in Lean.

\paragraph{Acknowledgments and AI assistance.}
The author thanks the contributors to Lean and Mathlib.
Reviews by Gemini and Claude informed the revision.
GPT-6.3 Astra contributed a review and a proof sketch proposing
the order-two symmetry cost and constructions.
OpenAI Codex (GPT-6.3 Astra) assisted in developing
and checking the arguments, including the harmonic estimates and
the order-three and order-four results, formalizing the proofs, checking references
and preparing the manuscript and figures.


\begin{thebibliography}{99}\small
\setlength{\itemsep}{3pt}
\item[]\hspace*{-\leftmargin}\parbox[t]{\dimexpr\linewidth+\leftmargin\relax}{%
For works with an arXiv link, all numbered references are to the indicated arXiv version.}
\bibitem{AW}
J. Alman and R. Williams,
\href{https://doi.org/10.1145/3055399.3055484}{Probabilistic rank and matrix rigidity},
\emph{Proc. 49th ACM STOC} (2017), 641--652.
\href{https://arxiv.org/abs/1611.05558v2}{arXiv:1611.05558v2} (2017).

\bibitem{A}
P. Amireddy, A. R. Behera, M. Paraashar, S. Srinivasan and M. Sudan,
\href{https://doi.org/10.1137/1.9781611978322.187}{Low degree local correction over the Boolean cube},
\emph{Proc. ACM--SIAM SODA} (2025), 5504--5511.
\href{https://arxiv.org/abs/2411.07374v2}{arXiv:2411.07374v2} (2024).

\bibitem{D}
J. E. Ducey, L. Engelthaler, J. Gathje, B. Jones, I. Pfaff and J. Plute,
\href{https://doi.org/10.5802/alco.406}{Integer diagonal forms for subset
intersection relations}, \emph{Algebraic Combinatorics} \textbf{8}
(2025), 29--57.

\bibitem{G}
S. Gao, \emph{Arithmetic matrix approximation and rank-constrained lifts},
\href{https://arxiv.org/abs/2612.36054v1}{arXiv:2612.36054v1} (2026).

\bibitem{GR}
J. von zur Gathen and J. R. Roche,
\href{https://doi.org/10.1007/BF01215917}{Polynomials with two values},
\emph{Combinatorica} \textbf{17} (1997), 345--362.

\bibitem{I}
E. J. Iona\c{s}cu,
\href{https://doi.org/10.1016/j.dam.2018.04.026}{A variation on bisecting the binomial coefficients},
\emph{Discrete Appl. Math.} \textbf{250} (2018), 276--284.
\href{https://arxiv.org/abs/1712.01243v2}{arXiv:1712.01243v2} (2018).

\bibitem{MR}
S. Moran and C. Rashtchian,
\href{https://doi.org/10.4230/LIPIcs.MFCS.2016.70}{Shattered sets and
the Hilbert function}, \emph{MFCS 2016}, LIPIcs \textbf{58}
(2016), 70:1--70:14.

\bibitem{N}
W. Nilsson, Rank with unrestricted divisible errors,
\emph{Journal of Certified and Reproducible Science} \textbf{1} (2026),
\href{https://certxiv.org/abs/certxiv:2612.00081v2}{certXiv:2612.00081v2}.

\bibitem{S}
A. Schrijver,
\href{https://homepages.cwi.nl/~lex/files/codes.pdf}{New code upper bounds
from the Terwilliger algebra and semidefinite programming},
\emph{IEEE Trans. Inform. Theory} \textbf{51} (2005), 2859--2866.

\bibitem{Sri}
M. K. Srinivasan,
\href{https://doi.org/10.1007/s10801-010-0272-2}{Symmetric chains, Gelfand--Tsetlin chains,
and the Terwilliger algebra of the binary Hamming scheme},
\emph{J. Algebraic Combin.} \textbf{34} (2011), 301--322.
\href{https://arxiv.org/abs/1001.0280v2}{arXiv:1001.0280v2} (2010).

\bibitem{W}
R. M. Wilson,
\href{https://doi.org/10.1016/S0195-6698(13)80046-7}{A diagonal form for
the incidence matrices of \(t\)-subsets vs. \(k\)-subsets},
\emph{European J. Combin.} \textbf{11} (1990), 609--615.

\bibitem{ZLH}
H. Zhu, Z. Li and M. Hayashi,
\emph{Nearly tight universal bounds for the binomial tail probabilities},
\href{https://arxiv.org/abs/2211.01688v1}{arXiv:2211.01688v1} (2022).
\end{thebibliography}
\end{document}